\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.48in,textheight=9.05in,
  headheight=14pt,headsep=17pt,footskip=28pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,58,81}
\definecolor{citeink}{RGB}{16,93,94}
\usepackage[unicode,bookmarksnumbered,bookmarksopen,
  bookmarksopenlevel=1,colorlinks,linkcolor=ink,citecolor=citeink,
  urlcolor=citeink,pdftitle={Quantum transmission near the cloning threshold
  of the qubit depolarizing channel},pdfauthor={Ruiqing Yan, Ting Gan},
  pdfkeywords={quantum capacity, depolarizing channel, coherent information,
  symmetric side channels, entanglement fidelity, stabilizer codes}]{hyperref}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
 {\LARGE\bfseries\color{ink} Quantum transmission near the cloning threshold\\[.22em]
 of the qubit depolarizing channel\par}
 \vspace{.75em}
 {\large Ruiqing Yan \qquad Ting Gan\par}
 \vspace{.22em}
 {\small School of Computer Science, Wuhan University\par}
\end{center}
\begin{abstract}
How many uses of a noisy qubit channel are needed to witness positive
quantum capacity? For the depolarizing channel with total Pauli error
probability $q=1/4-\delta$, we prove that positive private information
requires at least $\exp(c/\sqrt{\delta})$ unassisted uses for all
sufficiently small $\delta>0$. This also rules out positive coherent
information on shorter blocks. With a symmetric side channel, one use
of the depolarizing channel suffices to witness positive coherent
information. The assisted capacity is $\exp[-\Theta(1/\sqrt{\delta})]$,
and the lower bound uses a side output of dimension $O(\delta^{-1/2})$.

For any finite-dimensional channel with positive symmetric-side
capacity, zero quantum capacity is equivalent to a bound $F_e\le d^{-a}$
on entanglement fidelity with one $a>0$ for all message dimensions $d$
and all blocklengths. For the depolarizing channel we also characterize
a transition strictly below $1/4$ by an entropy inequality on all joint
receiver and environment states. At $q=1/4$, a fixed positive Bell
probability permits only $O(\log n)$ logical qubits in $n$ uses.
Isometric encoders onto stabilizer codes obey the power bound there
and, under bounded-weight check coverage, on an interval below $1/4$.
The exact unassisted threshold remains open.
\end{abstract}

\begingroup\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Consider a qubit subjected to a uniformly random nonidentity Pauli
error with probability $q$. With $P_1=X,P_2=Y,P_3=Z$ the channel is
\[
 \mathcal D_q(H)=(1-q)H+\frac q3\sum_{j=1}^3 P_j H P_j
       =N_t(H)=t H+(1-t)\tr(H) I/2,\qquad t=1-4q/3 .
\]
We ask when this channel, used independently with no feedback or
side communication, can transmit quantum information at positive
rate. Write
\[
 q_*=\sup\{q\in[0,3/4]:Q(\mathcal D_q)>0\},\qquad
 t_{\rm c}=2/3,\quad \delta=1/4-q,\quad \Delta=t-t_{\rm c}=4\delta/3.
\]
Output degradation orders this family. At $q=1/4$ the environment
contains a second copy of the receiver's marginal channel, so
$q_*\le1/4$. The precise location of the transition is open
(problem C11 in \cite{OQP}). Goel's three-use quadratic witness at
$q=0.22139222$ and the proposed transfer to positive capacity
\cite{Goel,Yu} would give $q_*>0.22139222$ by strictness and continuity.
Aharodni \cite{Aharodni} studies the threshold of that finite test.
None of our results relies on the transfer or on a numerical value
for $q_*$. We ask what a positive rate arbitrarily close to the
cloning point would require.

For a channel $M$ with Stinespring isometry $V:A\to B\otimes E$,
write $I_c(\rho,M)=S(B)-S(E)$ on $V\rho V^\dagger$. All entropies
and rates are in nats. The coding theorem \cite{Devetak} gives
\[
 Q(M)=\sup_{n\ge1}\frac1n\max_\rho I_c(\rho,M^{\otimes n}).
\]
For an ensemble with classical label $X$ the private information is
$I(X:B)-I(X:E)$. For a pure-state ensemble this is the coherent
information of its average. In particular a zero upper bound on the
private information rules out every coherent-information witness
at the same length.

\paragraph{The blocklength question.}
A positive value of coherent information on any finite block certifies
positive capacity. How long must the block be, even if we accept an
arbitrarily small gain? Theorem~\ref{thm:blocks}
gives an absolute $c>0$ for which
\begin{equation}\label{eq:opening}
 \delta(1+\log n)^2\le c,\quad \delta\ge0
 \quad\Longrightarrow\quad
 I(X:B^n)\le I(X:E^n)
\end{equation}
for every ensemble on $n$ qubits. The inputs may be entangled across
all uses. Thus positive private information requires
$n\ge\exp(c'/\sqrt{\delta})$ for sufficiently small $\delta>0$.
If $q_*<1/4$, this comparison could hold in a region where the
quantum capacity is already zero. We therefore give a second bound
at the unknown threshold. In that case a positive coherent information
at $q_*-\epsilon$ requires $n=\Omega_{q_*}(\log(1/\epsilon))$
(Theorem~\ref{thm:actual}). For inputs diagonal in a stabilizer
basis we can replace the logarithm by $1/\epsilon$. For general
inputs this stronger bound is equivalent to a uniform bound on the
relative derivative of coherent information per site at the threshold
(Theorem~\ref{thm:response}).

The distinction between the two centers matters when comparing
prior work. Bhalerao et al.\ \cite[Theorem 3]{Bhalerao} showed that
no finite list of blocklengths detects the whole positive region.
Mergen \cite{Mergen} obtained a logarithmic blocklength bound in
$1/\delta$ for coherent information as $q\uparrow 1/4$ and a
neighborhood of vanishing private information at each fixed length.
Our first bound gives an exponential obstruction for both quantities.
The second gives a rate of divergence at the other possible location
of the transition.

\paragraph{A channel that isolates the obstruction.}
A symmetric side channel delivers one share of a state on a symmetric
subspace to the receiver and the other to the environment.
Let $Q_{\rm ss}$ denote the quantum capacity with this resource
\cite{SSW}. Iyer et al.\ \cite[Theorems 4.9 and 5.17 and the remark
following Theorem 5.17]{Iyer} established positivity for $q<1/4$
and the order $\Theta(\delta^{-1/2})$ of the minimum side-output
dimension for one-use positivity. Their replacement probability is
$4q/3$ in our notation. We determine the scale of the assisted capacity
itself. For all sufficiently small $\delta>0$ we obtain
\begin{equation}\label{eq:opening-assisted}
 \exp(-C/\sqrt\delta)\le Q_{\rm ss}(\mathcal D_q)
 \le\exp(-c/\sqrt\delta).
\end{equation}
One channel use with side output dimension $O(\delta^{-1/2})$
suffices for the lower estimate. The dimension counts one output
share. The diamond distance to the cloning channel is $2\delta$,
by the triangle inequality for the Pauli mixture and the matching
Bell input.

The unassisted comparison \eqref{eq:opening} cannot simply be
conditioned on an arbitrary quantum memory. We prove upper and lower
bounds for the loss in the relative-entropy comparison with such a
memory, see \eqref{eq:relative} and \eqref{eq:relative-lower}.

\paragraph{A criterion for the unassisted threshold.}
Let $F_e$ be the probability of projection onto a normalized maximally
entangled vector after encoding one half, applying the channel and
decoding. When the dimension $d$ grows, how slowly can this probability
go to zero? Put
\[
 \xi(M)=\inf_{\text{all codes},\ d\ge2}\frac{-\log F_e}{\log d}.
\]
The infimum permits unlimited blocklength for each $d$. Our general
result (Theorem~\ref{thm:dimension}) states that
\[
 Q(M)=0\quad\Longleftrightarrow\quad Q_{\rm ss}(M)=0
               \ \text{or}\ \xi(M)>0 .
\]
In fact any channel with $\xi=0$ can be combined with any channel of
positive $Q_{\rm ss}$ to give positive quantum capacity.
The proof uses a simulated erasure channel twice. Its delivery
probability is allowed to tend to zero. Together with the assisted
positivity result, this gives the following equivalent forms of the
unresolved strict inequality. In each line the parameter may be chosen
separately.
\begin{enumerate}
\item $q_*<1/4$.
\item For some $0<q<1/4$ there is an $a>0$ such that $F_e\le d^{-a}$
for all message dimensions and all blocklengths.
\item For some such $q$, every heralded qubit code has a joint
probability of success and Bell error at least $c p^b$, where
$p$ is its success probability and $c>0,b<\infty$ are uniform.
\item For some such $q$ there is a finite $\beta$ for which
\begin{equation}\label{eq:opening-price}
 S(B^n)_\omega-S(E^n)_\omega\le
       \beta\sum_{i=1}^n\tr[(I-V V^\dagger)_i\omega]
\end{equation}
for every $n\ge1$ and every state of $B^n E^n$, with $V$ a minimal dilation of $\mathcal D_q$.
\end{enumerate}
The right side counts, in expectation, how many local tests of
membership in the isometry range fail, multiplied by $\beta$.
A physical channel output passes every test. The difficulty is to
control the entropy difference even on states that fail a few tests.
Theorems~\ref{thm:onebit} and~\ref{thm:bridge} give the last two
conversions. The reversed Schwarz inequality of
Theorem~\ref{thm:reverse} is an equivalent test for a positive
dimension exponent. It differs from the symmetrized quadratic
criterion for zero capacity in \cite{Goel}. For instance, an erasure
channel can have both $Q=0$ and $\xi=0$.

\paragraph{How close are the available inequalities?}
At $q=1/4$ and $k=\log d\le n\log 2$, our bound for arbitrary codes is
\[
 F_e\le \exp[-ck/\log(\mathrm e n/k)] .
\]
Thus even a fixed small positive fidelity permits only $O(\log n)$
logical qubits. This concerns a regime left open by exponential strong
converses at fixed positive rate
\cite{Kondra,Tomamichel,ChengTomamichel,Blowup}.
For stabilizer codes we obtain a length-independent power law. It
continues to hold for $0\le\delta\le c\exp(-Cw)$ whenever every
physical position belongs to some stabilizer check of weight at most
$w$ (Theorem~\ref{thm:stab}). The bound allows arbitrary recovery,
including joint use of the entire syndrome. There is no such coverage
hypothesis in the definition of $q_*$.

\paragraph{Proof strategy.}
The comparison \eqref{eq:opening} uses two paths between the receiver
and the environment. Along either path we replace one output at a
time. The difficult terms lie at high frequencies of the logarithm
of a spectral ratio. The other path supplies complementary systems
in a single purification, which control those terms. A common external
memory breaks this step. A different comparison, allowing a state to
leave the physical subspace, yields the upper bound in
\eqref{eq:opening-assisted}. An explicit family of rational functions
concentrating the entropy Hessian supplies matching examples.
Sections~\ref{sec:sharp} and~\ref{sec:correlation} distinguish the
optimal one-site estimate from the restrictions imposed by correlations
along an entire block. The stabilizer result uses a separate classical
comparison with random linear observations. Its main feature is to
take a reciprocal before averaging over those observations.

We use the trace norm $\|\cdot\|_1$, Hilbert--Schmidt norm $\|\cdot\|_2$
and operator norm $\|\cdot\|_\infty$. Inverses of singular positive
operators act on their supports. Relative entropy $D$ has its usual
support convention. Unless otherwise indicated, $c,C$ denote positive
absolute constants that may change at different occurrences.
In Sections~\ref{sec:dimension}--\ref{sec:reverse}, existential constants
may depend on the fixed channels, experiments, rates and exponents.
They are uniform over the blocklengths, codes and tests in each claim.

\section{A converse uniform in the message dimension}\label{sec:dimension}

Throughout, dimensions are finite, logarithms are natural, and $\Phi_d$ denotes the
normalized maximally entangled state of Schmidt rank $d$. For a channel $M$ put
\[
 f_d(M)=\sup_{n,\mathcal C,\mathcal D}
 \tr\Phi_d\,(\id\otimes\mathcal D M^{\otimes n}\mathcal C)(\Phi_d),
 \qquad
 \xi(M)=\inf_{d\ge2}\frac{-\log f_d(M)}{\log d}.
\]
Encoders and decoders are arbitrary channels. There is no restriction on $n$
as a function of $d$. In particular, $\xi$ tests rates tending to zero.
We use $Q_{\rm ss}$ for the capacity assisted by symmetric side channels
\cite{SSW}.

\begin{theorem}\label{thm:dimension}
For any two channels $M,N$,
\[
 \xi(M)=0,\qquad Q_{\rm ss}(N)>0
 \quad\Longrightarrow\quad Q(M\otimes N)>0.
\]
Consequently
\begin{equation}\label{eq:alternative}
 Q(N)>0\quad\Longleftrightarrow\quad Q_{\rm ss}(N)>0
 \ \text{ and }\ \xi(N)=0.
\end{equation}
If $Q_{\rm ss}(M)=\xi(M)=0$, then $Q(M\otimes N)>0$ if and only if
$Q_{\rm ss}(N)>0$.
\end{theorem}

In particular, $Q(N)=0<Q_{\rm ss}(N)$ implies the existence of an $a>0$
such that \emph{every} code of \emph{every} length has entanglement fidelity at
most $d^{-a}$. A strong converse at each fixed positive rate
\cite{ChengTomamichel,Blowup} does not give this conclusion by interchanging
limits.

Smith and Yard \cite{SY} used an erasure channel to convert private
information into coherent information. Zhu and Wang exhibited a fixed
qutrit channel that activates every channel of positive private capacity
\cite[Theorem S17]{ZW} and studied private communication with erasure
probabilities arbitrarily close to one \cite{ZWprivate}. Here the two
hypotheses concern different resources. The first channel need only have
$\xi=0$, and the second need only have positive symmetric-side capacity.

The proof uses two conversions. The first creates a private bit using an
auxiliary system with very small delivery probability. The second converts the
private bit to coherent information. The two delivery probabilities may be
different.

\subsection{A coding estimate for two marginal experiments}

We recall the quantitative form of private coding that we need. The two outputs
in the lemma need not admit a joint realization.

\begin{lemma}\label{lem:wiretap}
Let $w\mapsto(\rho_w,\sigma_w)$ be two finite classical-to-quantum experiments
with an input distribution for which $g=\chi_\rho-\chi_\sigma>0$.
For $0<r<g$, $2\le L_m\le e^{mr}$ and all sufficiently large $m$, there are
stochastic encodings of a uniform $X\in[L_m]$ into words of length $m$ such that
\[
 H(X|Y^m)\le e^{-cm},\qquad I(X:Z^m)\le e^{-cm},
\]
where $Y,Z$ denote the respective outputs and $c>0$ may depend on the experiments, input law and $r$, but is independent of $m,L_m$.
The decoding error at $Y^m$ and the trace distance from a product with $X$ at
$Z^m$ can both be taken exponentially small.
\end{lemma}

\begin{proof}
Here are details to fix the error dependence in the usual wiretap argument
\cite{Devetak}. Write $\delta=(g-r)/16$. On either side let $H$ denote the
entropy of the average state, and $h$ the mean entropy of a conditional state.
Take the spectral projections $P,P_{\boldsymbol w}$ for the average product
state and the conditional word state at negative log eigenvalues within
$m\delta$ of $mH,mh$, respectively. The first discarded mass and the mean
of the second are at most $\tau=2\exp(-2m\delta^2/J^2)$, where $J\ge1$ bounds
all negative log \emph{positive} one-letter eigenvalues. Indeed the two
spectral sampling procedures give sums of independent bounded variables,
the second after averaging over words.

For each message draw $K=\lceil\exp(m(\chi_\sigma+4\delta))\rceil$
independent words from the product law and mix them uniformly. On the first
side decode all $L_m K$ indices with the square-root measurement associated
to $P P_{\boldsymbol w}P$. The expected miss on the transmitted word is at most
$\tau+2\sqrt\tau$ by gentle projection. Against an independent word the mean
acceptance is at most $e^{-m(\chi_\rho-2\delta)}$, by the rank bound for
$P_{\boldsymbol w}$ and the spectral bound on $P$. The Hayashi--Nagaoka
inequality \cite[Lemma 2]{HN} bounds the expected error by
\[
 2(\tau+2\sqrt\tau)+4 L_m K e^{-m(\chi_\rho-2\delta)}.
\]
On the second side truncate a word state to
$T_{\boldsymbol w}=P P_{\boldsymbol w}\sigma_{\boldsymbol w}P_{\boldsymbol w}P$.
The mean trace norm cost is at most $\tau+2\sqrt\tau$. The mean squared
Hilbert--Schmidt norm of the difference between a bin average of $T$ and
$\mathbb E T$ is at most $e^{-m(h-\delta)}/K$, by independence and
$\|T_{\boldsymbol w}\|_\infty\le e^{-m(h-\delta)}$. Its mean trace norm is
therefore at most $(e^{m(\chi_\sigma+2\delta)}/K)^{1/2}$, by the rank bound
for $P$. Twice the truncation cost suffices to compare the original bin to
the unconditional product state. Both estimates decay exponentially. Fix a
codebook attaining their sum in expectation or better. Fano's inequality and
continuity of conditional entropy \cite{Winter} give the assertion, since
$\log L_m=O(m)$.
\end{proof}

\subsection{Extracting a rarely delivered auxiliary system}

Write $\mathcal E_{p,k}$ for the erasure channel on $k$ dimensions with
\emph{delivery} probability $p$.

\begin{lemma}\label{lem:simulation}
If $\xi(M)=0$, there are arbitrarily large $d$ and numbers
$p_d=d^{-o(1)}$ such that for every $k\le\sqrt d$ a finite mixture of
encoded and decoded uses of $M$ realizes a channel with a dilation at
operator norm distance at most $2d^{-1/4}$ from a dilation of
$\mathcal E_{p_d,k}$.
\end{lemma}

\begin{proof}
Choose codes with Bell overlap $F=d^{-o(1)}$. Tensoring a code
preserves $-\log F/\log d$, so we may take $d\to\infty$. Conjugate the input and undo the
conjugation at the output, averaging over the unitary group. By isotropic
twirling the channel becomes
\[
 p_d\,\id+(1-p_d)\tr(\cdot) I_d/d,\qquad
 p_d=(d^2 F-1)/(d^2-1).
\]
The average lies in the finite convex hull by compactness. Embed a $k$-space
at the input and test membership at the output, replacing the outside
component by an erasure symbol. This moves a mass
$\epsilon=(1-p_d)k/d$ from the erasure branch to a completely mixed output
in the $k$-space. Use orthogonal environment flags for the three branches.
Compared to a flagged dilation of the ideal erasure, the squared difference
on a unit vector is
\[
 \epsilon+\big(\sqrt{1-p_d}-\sqrt{1-p_d-\epsilon}\big)^2
 \le 2\epsilon .
\]
The bound holds with an arbitrary reference. Extra zero branches at the
environment do not change the information quantities.
\end{proof}

\subsection{Two conversions}

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
Let $B,E$ be complementary outputs of $N$ on input $A$. The variational
formula of Smith, Smolin and Winter \cite[Lemma 1 and Theorem 2]{SSW} reads
\begin{equation}\label{eq:ss}
 2Q_{\rm ss}(N)=\sup_{\rho_{RAF}}\{I(R:BF)-I(R:EF)\}.
\end{equation}
Fix a positive gap. Conjugate $R$ by a uniformly random member of a unitary
error basis and use its index as a classical letter. With $S=RF$ the
resulting ensemble on $AS$ has a constant $A$ marginal. Its Holevo difference
on $BS,ES$ is exactly the gap, because averaging replaces $R$ by an
independent maximally mixed system. The two uses of $S$ describe separate
marginal experiments.

Apply Lemma~\ref{lem:wiretap} with two messages and $m=\lfloor b\log d\rfloor$,
where $b>0$ is small enough that $(\dim S)^m\le\sqrt d$. Send $A^m$
through $N^{\otimes m}$ and $S^m$ through the ideal erasure of
Lemma~\ref{lem:simulation}. When delivery fails Bob sees no information
about $X$ on $B^m$ alone. Similarly, on delivery the environment sees no
information on $E^m$ alone. The private information is therefore at least
\[
 p_d(\log 2-e^{-cm})-(1-p_d)e^{-cm}.
\]
Replacing the erasure by its simulation changes this by
$O(d^{-1/4}\log d)$, by continuity of conditional entropy with the
\emph{binary} label and the bound on the two dilations. Since the leading
term dominates both errors, we can fix a finite processed channel $W$ and
an ensemble on its input with strictly positive private information.
At this point $W$ may still be a mixture of codes. It and the
positive private-information gap are fixed before choosing the second
sequence of dimensions.

Apply Lemma~\ref{lem:wiretap} again, to this fixed ensemble and complementary
outputs $B',E'$ of $W$. Take a fresh dimension $d$ from the sequence and
$m=\lfloor b'\log d\rfloor$. Purify the two resulting mixed input words
in orthogonal sectors of one register $K$ of dimension at most
$2(\dim\operatorname{in} W)^m\le\sqrt d$, choosing $b'>0$ sufficiently
small. Use the equally weighted mixture of the purifications as input to
$W^{\otimes m}\otimes\mathcal E_{p_d,\dim K}$. Its coherent information is
\begin{equation}\label{eq:SY}
 p_d H(X|E'^m)-(1-p_d)H(X|B'^m)
 \ \ge\ p_d\log 2-e^{-c'm}.
\end{equation}
Indeed, on delivery the entropy of $B'^m K$ is $\log 2$ plus the mean
entropy of the conditional $E'^m$ states by orthogonality and purity.
On loss the roles reverse. This is the private-to-quantum conversion of
Smith and Yard \cite{SY}. The input mixture has rank two, so continuity
of conditional entropy with a two-dimensional purifying reference again
gives a cost $O(d^{-1/4}\log d)$ for the simulation. The resulting
coherent information is positive.

Finally expand all mixtures, including those internal to each copy of $W$.
For the fixed input, coherent information is convex in the channel by
concavity of conditional entropy. Some deterministic choice of all branches
therefore has positive coherent information. That choice is a finite
encoding and decoding of uses of $M$ and $N$, which may be padded to an
equal number by ignoring unused slots. The quantum coding theorem
\cite{Devetak} and concatenation prove the claim without shared randomness.

If $Q(N)>0$, reliable transmission gives $\xi(N)=0$ and $Q_{\rm ss}(N)>0$.
Setting $M=N$ and using $Q(N^{\otimes2})=2Q(N)$ proves the converse. The last assertion follows from
additivity of $Q_{\rm ss}$ \cite{SSW}.
\end{proof}

\begin{corollary}\label{cor:arbitrary}
Let $N$ be nonconstant and write $a=\xi(N)$. For any state on a
$d$-dimensional reference and any number of channel inputs, the overlap
after transmission and arbitrary decoding with $\Phi_d$ is at most $d^{-a}$.
\end{corollary}
\begin{proof}
Average the given state over a unitary error basis on the reference, recording
the index as a classical output of the preparation. The new reference marginal
is $I_d/d$, so this is the normalized Choi state of a channel encoder.
Transmit the index in additional uses of $N$ and undo the reference rotation
by its conjugate on the decoded system. Arbitrarily small error is possible
for this fixed alphabet, since $N$ is nonconstant and hence can transmit a
classical bit. The original overlap is recovered in the limit.
\end{proof}

\begin{remark}\label{rem:half}
The premise on $Q_{\rm ss}$ in \eqref{eq:alternative} matters.
A qubit erasure channel with delivery probability $0<p\le1/2$ is
antidegradable, hence has $Q_{\rm ss}=0$ by symmetric extendibility.
Nevertheless $\xi=0$. Encode $|i\rangle$ as the binary word of length
$d$ with its only excitation at $i$. Given the surviving positions $S$,
decode each surviving excitation to its original label. On that branch
the overlap is at least $|S|^2/d^2$, with mean at least $p^2$.
\end{remark}

\section{A test on a single logical qubit}\label{sec:onebit}

A heralded code has a trace-nonincreasing decoding branch, called
success. With a Bell input $\Phi_2$ let $p$ be the probability of success
and $e$ the joint probability of success and failure of the Bell test.
The conditional infidelity is $e/p$ when $p>0$. Define the qubit channel
\[
 \mathcal A(X)=\frac13\sum_{j=1}^3P_j X P_j
       =\frac{2\tr(X) I-X}{3}.
\]
Thus $\mathcal A$ applies a uniformly random nonidentity Pauli.
For a qubit reference $R$, put
\[
 \omega=(\id_R\otimes M^{\otimes n})(\rho),\qquad
 \sigma=(\mathcal A\otimes\id)(\omega)
        =(2I_R\otimes\omega_B-\omega)/3 .
\]
Here $B$ denotes the full receiver. The following criterion has no
regularity assumption on the channel, and neither the reference nor the
target grows with $n$.

\begin{theorem}\label{thm:onebit}
For every finite-dimensional channel $M$ the following are equivalent.
\begin{enumerate}
 \item $\xi(M)>0$.
 \item There exist $c>0$ and $b\ge1$ such that $e\ge c p^b$ for every
 heralded qubit code of every blocklength.
 \item There exist $C<\infty$ and $0<a<1$ such that
 \begin{equation}\label{eq:test}
 \tr\omega Y\le C(\tr\sigma Y)^a
 \end{equation}
 for every $n$, every pure input on $R$ and the $n$ channel inputs,
 and every effect $0\preceq Y\preceq I$.
 \item For some $s>0$,
 \begin{equation}\label{eq:petz}
 \sup_{n,\rho\ {\rm pure}}\tr\omega^{1+s}\sigma^{-s}<\infty .
 \end{equation}
 The expression is infinite unless $\operatorname{supp}\omega\subseteq
 \operatorname{supp}\sigma$.
\end{enumerate}
\end{theorem}

It follows that $q_*<1/4$ if and only if \eqref{eq:petz} holds at
some $q<1/4$ in the depolarizing family. Failure at $q=1/4$ for every
$s>0$ suffices for $q_*=1/4$, by degradation and Theorem~\ref{thm:dimension}.
In \eqref{eq:petz} the second state is fixed by the first. In fact it
is separable, since $\mathcal A$ measures the spin along a uniformly
chosen Pauli axis and prepares the opposite eigenstate.

\begin{proof}
Suppose $\xi(M)=\alpha>0$. Complete the failed branch by a fixed
erasure symbol. Twirl the qubit as in Lemma~\ref{lem:simulation}.
The resulting channel has success map
\[
 (p-4e/3)\id+(4e/3)\tr(\cdot) I/2
\]
and is within $8e/3$ in diamond norm of an erasure with delivery $p$.
This estimate also holds when the coefficient of $\id$ is negative.
Use $d$ independent copies and encode a $d$-dimensional system in the
one-excitation subspace of the $d$ qubits. For the ideal erasures,
conditional on a delivered set $J$, decode a surviving excitation by
its index. The surviving part alone gives Bell overlap $(|J|/d)^2$.
The mean overlap is at least $p^2$. By a telescoping bound for the
diamond norm and linearity of overlap in the twirling mixture,
\begin{equation}\label{eq:pulse}
 d^{-\alpha}\ge p^2-8de/3.
\end{equation}
For $p>0$ choose $d=\lceil(2/p^2)^{1/\alpha}\rceil$. This proves
item 2 with $b=2+2/\alpha$.

Conversely if $\xi(M)=0$, twirl the $d$-dimensional codes in the proof of
Lemma~\ref{lem:simulation} and restrict to two dimensions. Report success
precisely on return to that subspace. Then
$p\ge d^{-o(1)}$ and $e\le 2/d$. Any bound in item 2 survives averaging
over the deterministic branches by convexity of $p^b$, a contradiction.

To compare items 2 and 3, a success decoder $\mathcal D$ pulls the Bell
test back to $Y=(\id\otimes\mathcal D^*)(\Phi_2)$. Conversely every
$Y\succeq0$ with $\tr_R Y\preceq I/2$ arises this way by the Choi
correspondence. For the state $\omega$ before decoding,
\[
 p-e=\tr\omega Y,\qquad e=3\tr\sigma Y,
\]
because the three rotated Bell projections sum to $I-\Phi_2$.
Item 3 extends to mixed inputs by concavity. The two identities then
give item 2. For the reverse implication, any effect divided by four
meets the partial trace constraint. Arbitrary reference marginals can
be used as in Corollary~\ref{cor:arbitrary}, with the same approximation
for both probabilities. On correct decoding of the classical index,
the conjugate correction preserves success and the successful Bell
overlap. Taking the limit in item 2 for the branch associated with
$Y/4$ gives $c(\tr\omega Y/4)^b\le 3\tr\sigma Y/4$.
For a constant channel the two states satisfy
$\omega\preceq3\sigma$ directly. This proves item 3, reducing the exponent
slightly if necessary.

Finally item 4 implies item 3 by the data processing inequality for the
Petz R\'enyi divergence under a binary measurement \cite{Petz}, reducing
$s$ to at most one by scalar interpolation of the spectral sum.
Here is the converse, including a way to avoid a dimension factor from
pinching. For $\tau\ge1$ write $L_\tau=(\omega-\tau\sigma)_+$. Testing
on its support in \eqref{eq:test} yields
\[
 \tr L_\tau\le\sup_{x\ge0}(Cx^a-\tau x)
       \le C'\tau^{-a/(1-a)}.
\]
Since $\omega\preceq\tau\sigma+L_\tau$, contraction factorization gives
$\sqrt\omega=\sqrt{\tau\sigma}\,K+\sqrt{L_\tau}\,K'$ with $K,K'$
contractions. In eigenbases $\omega|i\rangle=x_i|i\rangle$,
$\sigma|j\rangle=y_j|j\rangle$, restrict the entries
$\langle j|\sqrt\omega|i\rangle$ to $x_i>u y_j$. The first term in the
factorization has squared Hilbert--Schmidt mass there at most
$\tau\sum_i x_i\|K|i\rangle\|^2/u\le\tau/u$. The second has mass at
most $\tr L_\tau$. Taking $\tau=u^{1-a}$ for $u\ge1$ gives
\[
 \sum_{x_i>u y_j} x_i|\langle j|i\rangle|^2\le C''u^{-a}.
\]
Integration gives \eqref{eq:petz} for every $0<s<a$.
\end{proof}

There is also a direct test using only vectors and the error distribution.
For qubit depolarization let $P_w$ be the $n$-qubit Pauli labelled by $w$,
with law $\pi_q^{\otimes n}$, $\pi_q=(1-q,q/3,q/3,q/3)$.
For an encoder with Kraus operators $V_l$ and a success decoder with
Kraus operators $K_j$ write $A_{jlw}=K_j P_w V_l$. Then
\begin{equation}\label{eq:matrix-test}
 p=\tfrac12\mathbb E_w\sum_{j,l}\|A_{jlw}\|_2^2,\qquad
 e=\tfrac12\mathbb E_w\sum_{j,l}
 \|A_{jlw}-\tfrac12(\tr A_{jlw})I\|_2^2 .
\end{equation}
Here $\|\cdot\|_2$ is the Hilbert--Schmidt norm. These follow by
decomposing each two-by-two matrix into its scalar and traceless parts.

\section{A reversed Schwarz inequality}\label{sec:reverse}

There is a second way to eliminate the message dimension. It uses only
one observable and the adjoint of the original channel. Write
$\Psi_n=(M^{\otimes n})^*$ and set
\[
 r(M)=\sup\{s\in(0,1]\ :\
 \Psi_n(X)^\dagger\Psi_n(X)\preceq \Psi_n(XX^\dagger)^s
 \ \text{for all }n,\ \|X\|_\infty\le1\},
\]
with supremum zero for an empty set. The order of the two factors
\emph{inside} $\Psi_n$ on the right is essential. In the other order
the ordinary Schwarz inequality always gives $s=1$.

\begin{theorem}\label{thm:reverse}
For every channel,
\begin{equation}\label{eq:reverse}
 \min\{\xi(M),1\}\ \le\ r(M)\ \le\ 2\xi(M).
\end{equation}
The same supremum $r(M)$ is obtained by requiring only
\begin{equation}\label{eq:projection-reverse}
 \big\|M^{\otimes n}(|u\rangle\langle v|)P\big\|_1^2
 \le \big(\tr P M^{\otimes n}(|u\rangle\langle u|)\big)^s
\end{equation}
for unit vectors $u,v$ and receiver projections $P$.
\end{theorem}

\begin{proof}
First take a contraction $X$ and a unit vector $u$, put $\Psi=\Psi_n$,
and set $a=\langle u|\Psi(XX^\dagger)|u\rangle$.
Let $v$ be a unit vector orthogonal to $u$ along the orthogonal
component of $\Psi(X)u$, if this component is nonzero.
Use $d$ copies of the block and encode $|i\rangle$ as $v$ in position
$i$ and $u$ in every other position. At the receiver use the contraction
\[
 \sum_{i=1}^d |i\rangle\otimes
 \left(\bigotimes_{j\ne i} (I-XX^\dagger)^{1/2}_j\right)
 (X^\dagger)_i .
\]
Its squared norm is at most one, since the effects in the sum of
squares are the disjoint outcomes of exactly one success in a product
measurement. Trace out the residual space and complete the decoder
on failure. Let $V$ be a block dilation. In the successful Bell
amplitude take the component along $(Vu)^{\otimes d}$ on the residual
and environment systems. All $d$ terms agree, giving
\[
 d^{-\xi(M)}\ge
 |\langle v|\Psi(X)|u\rangle|^2
 \langle u|\Psi((I-XX^\dagger)^{1/2})|u\rangle^{2(d-1)}
 \ge |\langle v|\Psi(X)|u\rangle|^2(1-a)^{2(d-1)} .
\]
The squared component along $u$ is at most $a$ by scalar
Cauchy--Schwarz. For $0<a\le1/2$ choose $d=\lfloor1/a\rfloor$.
Then $d\ge1/(2a)$ and $(1-a)^{2(d-1)}\ge\exp(-2)$, uniformly in
the blocklength and the contraction.
For $a=0$ let $d$ tend to infinity, and for $a>1/2$ use contractivity.
Thus for $0<s\le\min(\xi(M),1)$,
\begin{equation}\label{eq:scalar-reverse}
 \|\Psi(X)u\|^2\le C a^s .
\end{equation}
Tensor powers of $X,u$ remove $C$. To pass to the operator inequality
put $H=\Psi(X)^\dagger\Psi(X)$ and $K=\Psi(XX^\dagger)$. On each
eigenspace of $K^{\otimes l}$, the scalar estimate bounds the
compression of $H^{\otimes l}$ by the corresponding eigenvalue to
power $s$. Pinching costs at most the number of distinct eigenvalues,
polynomial in $l$ for this fixed $K$. Conjugate by $(K^{-s/2})^{\otimes l}$
on the support and take $l$th roots. The kernel is annihilated by $H$
already by \eqref{eq:scalar-reverse}. This proves the first inequality.

For the second, fix any decoder, dilated as
$\sum_i|i\rangle\otimes D_i$, with $\sum_iD_i^\dagger D_i=I$.
By linearity it suffices to bound the Bell probability for a pure
reference-input state $\sum_i\sqrt{p_i}|i\rangle|u_i\rangle$ with
normalized $u_i$. Write $a_{ij}=\langle u_j|\Psi(D_i^\dagger D_i)|u_j\rangle$.
Apply the proposed inequality to $X=D_i^\dagger D_j$ and use scalar
Jensen. The Bell probability is at most
\[
 \frac1d\sum_{i,j}\sqrt{p_i p_j}
 |\langle u_i|\Psi(D_i^\dagger D_j)|u_j\rangle|
 \le \frac1d\sum_{i,j}\sqrt{p_i p_j}\,a_{ij}^{s/2}
 \le d^{-s/2}.
\]
The last step is Cauchy--Schwarz in $i$, since $\sum_i a_{ij}=1$,
followed by $\sum_j\sqrt{p_j}\le\sqrt d$.

Finally \eqref{eq:projection-reverse} is the scalar estimate for
$X=PU$, maximized over unitary $U$, by trace norm duality. Conversely
write $X=|X^\dagger|U$ and
$|X^\dagger|=\int_0^1 P_y\,dy$, with $P_y$ the spectral projection for
eigenvalues at least $y$. Then $\langle u|\Psi(P_y)|u\rangle\le a/y^2$.
For any exponent $s<1$ in \eqref{eq:projection-reverse}, integration
gives $\|\Psi(X)u\|\le a^{s/2}/(1-s)$. Tensoring and pinching as above
finish the proof. The endpoint follows by a limit.
\end{proof}

In particular a \emph{single} $s>0$ valid at all lengths for some
$t>t_{\rm c}$ proves a strict zero interval. To prove positivity up to
the cloning point it suffices to violate \eqref{eq:projection-reverse}
at $t_{\rm c}$ for arbitrarily small $s>0$. There is no inverse
spectral gap or dimension factor in this statement.

\section{An entropy inequality for the bare channel}\label{sec:energy}

An isometry $V:A\to B\otimes E$ determines a projection $\Pi=VV^\dagger$.
Write
\[
 G_n=\sum_{i=1}^n(I-\Pi_i),\qquad
 h(\omega)=\tr G_n\omega,\qquad
 U_\beta(V)=\sup_{n,\omega}
 \frac{S(B^n)_\omega-S(E^n)_\omega-\beta h(\omega)}{n}.
\]
Here $\beta\ge0$ and the supremum includes \emph{all} states of $B^nE^n$.
Thus the question $U_\beta=0$ asks for a single linear cost for leaving
the isometry range, uniformly over the number of sites. On that range the
entropy difference is exactly the coherent information. In particular
$U_\beta\ge Q$ by the quantum coding theorem. We first identify the states
that determine this cost.

\subsection{Exact logical subsystems}

Call a state \emph{logical of dimension $d$} if it has a purification
\begin{equation}\label{eq:logical}
 |\lambda\rangle_{RB^nE^n}
  =(I_R\otimes U\otimes I_{E^n})
   \bigl(|\Phi_d\rangle_{RL}\otimes|\chi\rangle_{JE^n}\bigr),
 \qquad U:L\otimes J\longrightarrow B^n\ \text{isometric}.
\end{equation}
In particular $R$ is independent of $E^n$ and can be recovered as one
half of a Bell pair by acting on $B^n$ alone. The state is a test of the
subspace. It need not be the output of a physical code.

\begin{theorem}\label{thm:logical}
For every finite-dimensional isometry and every $\beta\ge0$,
\begin{equation}\label{eq:logical-sup}
 U_\beta(V)=\sup_{n,d,U,\chi}
 \frac{\log d-\beta h(\lambda)}{n}.
\end{equation}
The receiver in \eqref{eq:logical} needs no additional dimensions.
\end{theorem}

\begin{proof}
The entropy difference for \eqref{eq:logical} is $\log d$. A pure state
in the physical range realizes zero at $d=1$. For the reverse inequality
fix a state $\omega$ of $n$ sites with
$I=S(B^n)-S(E^n)>0$ and $0<R_0<I$. Purify it on an additional system
$X$. Take $m$ independent copies. By the hashing inequality
\cite{DW}, a one-way protocol from $X^m$ to $B^{nm}$ distils entanglement
of dimension $d_m=\lfloor e^{mR_0}\rfloor$ with fidelity tending to one.

We use the protocol only to select a test vector in the variational
problem. It supplies no communication to a physical code.

First project the environment onto a typical subspace of rank at most
$\exp(m(S(E^n)+\epsilon))$, where $R_0+\epsilon<I$, and normalize.
The trace distance to the original state tends to zero. The same protocol
still works, and the new energy is at most $m(h(\omega)+o(1))$, since
$\|G_{nm}\|\le nm$ and $n$ is fixed. Refine the sender's instrument to
single Kraus branches. Before the conditional decoder the mean energy is
unchanged. Discard branches whose infidelity exceeds the square root of
the mean infidelity, then select a remaining branch of least energy.
This gives a pure state on $R B^{nm}E^{nm}$ of energy at most
$m(h(\omega)+o(1))$, with $\dim R=d_m$ and asymptotically perfect
recovery. The zero-error case uses all the branches.

Consequently the marginal on $R E^{nm}$ is at vanishing trace distance from
$I_R/d_m\otimes\lambda_{E^{nm}}$, where $\lambda_{E^{nm}}$ denotes the
environment marginal of this branch. This follows by dilating the decoder
and using purity of the target Bell state. Moreover
\[
 d_m\rank\lambda_{E^{nm}}
 \le e^{m(R_0+S(E^n)+\epsilon)}
 < e^{m S(B^n)}\le(\dim B)^{nm}.
\]
Uhlmann's theorem therefore supplies a purification of the product
\emph{on the original receiver} at vanishing trace distance from the
selected branch. It has form \eqref{eq:logical}, and the energy changes
by $o(m)$. Divide by $nm$ and let $R_0$ increase to $I$.
\end{proof}

One can eliminate $\chi$ as well. For fixed $U$ put
$\mathcal A_U(Y)=d^{-1}\tr_L U^\dagger YU$. The minimum energy at this
embedding is
$\lambda_{\min}((\mathcal A_U\otimes\id)(G_n))$. A single global embedding $U$ is
used for all summands of $G_n$.

\subsection{The optimal single-site comparison}

For the qubit depolarizing channel
$N_t(X)=tX+(1-t)\tr(X)I/2$, use a minimal dilation $V_t$ and its
range projection $\Pi_t$. Indicate the parameter by a subscript on $G$
and $h$. The total nonidentity Pauli probability is $q=3(1-t)/4$.
Set $W_z=\Pi_t+\sqrt z(I-\Pi_t)$ for $0\le z\le1$.
We write $\succeq_{\rm cp}$ for the completely positive order.

\begin{lemma}\label{lem:cp}
Let $0<t<T<1$. There is a channel $\mathcal R:BE\to A$ with
\begin{equation}\label{eq:cp}
 N_T\mathcal R\succeq_{\rm cp}
       \tr_E W_z(\cdot) W_z
\end{equation}
if and only if
\begin{equation}\label{eq:zstar}
 z\le z_*(t,T)=\frac{T(T-t)}{1-t}.
\end{equation}
\end{lemma}

\begin{proof}
Write $s=t/T$. There is an isometry $J:E_t\to E_T\otimes E_s$ satisfying
$(V_T\otimes I)V_s=(I\otimes J)V_t$ by uniqueness of minimal dilations.
Define
\[
 A_0=(I\otimes J^\dagger)(V_T\otimes I).
\]
We claim that \eqref{eq:cp} is equivalent to $W_z^2\preceq A_0 A_0^\dagger$.
For sufficiency factor $W_z=A_0 L$ with $L$ a contraction. Use $L$ as
one branch of a dilation of the preprocessor, completing its other branch
into an orthogonal environment. Projecting the two environments onto
the range of $J$ on the first branch gives the desired subchannel.

Conversely, suppose a preprocessing isometry $L_0:BE_t\to A\otimes F$
works. On inputs in $\operatorname{ran} V_t$ the difference in
\eqref{eq:cp} has trace zero and vanishes. Invertibility of $N_T$ gives
$L_0 V_t=(I\otimes K)V_s$ for an isometry $K:E_s\to F$.
A subchannel of a dilated channel is obtained by an environment
contraction, so for some contraction $C:E_T\otimes F\to E_t$,
\[
 W_z=(I\otimes C)(V_T\otimes I_F)L_0.
\]
This follows also by concatenating Kraus lists for the subchannel and
the positive remainder and using uniqueness of dilations. Restriction to
the physical range and minimality give $C(I\otimes K)J=I$. A contraction
that inverts an isometry is its adjoint, by equality in Cauchy--Schwarz.
Thus $W_z=A_0(I\otimes K^\dagger)L_0$, as claimed.

To evaluate the order relation, test on the columns
$(P_i\otimes I)V_t$ for the four Paulis $P_0=I,P_1,P_2,P_3$.
They span $B\otimes E_t$ because the four Kraus operators are a basis of
the qubit matrices. The blocks of $I,\Pi_t,A_0 A_0^\dagger$ in these
coordinates are respectively
\[
 N_t(P_iP_j),\quad N_t(P_i)N_t(P_j),\quad
 N_s\big(N_T(P_i)N_T(P_j)\big).
\]
Their zeroth rows and columns agree. On the other three coordinates the
differences of the third and first matrices from the second are
\[
 (T-t)(T I+t H),\qquad (1-t)(I+t H),\qquad
 H=[P_iP_j]_{i,j=1}^3.
\]
Since $H^2=3H$ with both eigenvalues present, the smaller generalized
eigenvalue of the two differences is $T(T-t)/(1-t)$. This proves
\eqref{eq:zstar}.
\end{proof}

\subsection{A threshold criterion with no input constraint}

Define the energy per logical nat by
\[
 \gamma(t)=\inf_{n\ge1,d\ge2,U,\chi} h_t(\lambda)/\log d .
\]
Write $t_{\rm c}=2/3$ for the cloning point. A positive symmetric-side
capacity for every $t>t_{\rm c}$ follows from the construction in
Section~\ref{sec:lower} close to $t_{\rm c}$, and then from output
degradation.

\begin{theorem}\label{thm:bridge}
If $0<t<T<1$, $T>t_{\rm c}$ and $Q(N_T)=0$, then
\begin{equation}\label{eq:price}
 \gamma(t)\ge\frac{\xi(N_T)}{\log(1/z_*(t,T))}>0,\qquad
 S(B^n)_\omega-S(E^n)_\omega
 \le\frac{\log(1/z_*(t,T))}{\xi(N_T)}\,h_t(\omega)
\end{equation}
for all $n$ and all states $\omega$. In particular
\begin{align}
 q_*<1/4
 &\quad\Longleftrightarrow\quad
 \gamma(t)>0\ \text{for some }t>t_{\rm c}\label{eq:strict}\\
 &\quad\Longleftrightarrow\quad
 U_\beta(V_t)=0\ \text{for some }t>t_{\rm c},\ \beta<\infty .\nonumber
\end{align}
The endpoint condition $\gamma(t_{\rm c})=0$ suffices for $q_*=1/4$.
\end{theorem}

\begin{proof}
Fix a vector \eqref{eq:logical} and a decoding channel recovering its
Bell pair exactly. Pull the Bell test back to an effect $P$ on $R B^n$.
Then $P\otimes I$ dominates $|\lambda\rangle\langle\lambda|$.
Preprocess the state by $\mathcal R^{\otimes n}$ and use $N_T^{\otimes n}$
and the fixed decoder. By Corollary~\ref{cor:arbitrary},
Lemma~\ref{lem:cp} and scalar Jensen, at $z=z_*(t,T)$,
\begin{equation}\label{eq:jensen}
 d^{-\xi(N_T)}
 \ge\langle\lambda| W_z^{\otimes n}(P\otimes I)W_z^{\otimes n}|\lambda\rangle
 \ge|\langle\lambda|z^{G_{t,n}/2}|\lambda\rangle|^2
 \ge z^{h_t(\lambda)}.
\end{equation}
Apply Theorem~\ref{thm:dimension} and then Theorem~\ref{thm:logical}.
In particular, $\gamma(t)>0$ implies $U_{1/\gamma(t)}(V_t)=0$ by
\eqref{eq:logical-sup}. A finite bound with $\beta>0$ gives
$\gamma(t)\ge1/\beta$ by testing logical states.
Conversely a finite linear cost at $t$ implies $Q(N_t)=0$ by testing
the physical range. If $q_*<1/4$, take $t_{\rm c}<t<T$ in the interval
of zero capacity. The same argument with $t=t_{\rm c}$ proves the
endpoint implication.
\end{proof}

At $t=t_{\rm c}$ no bounded logical dimension can witness $\gamma=0$.
Indeed in cloning coordinates $E=CF$ the image is symmetric in $B,C$.
For the product $S$ of the local swaps, $G_{t_{\rm c},n}\succeq(I-S)/2$.
After swapping, the fixed Bell decoder in \eqref{eq:jensen} sees a product
with $I_R/d$ and succeeds with probability $1/d^2$. Hence
$|\langle\lambda|S|\lambda\rangle|\le1/d$ and
\begin{equation}\label{eq:swap}
 h_{t_{\rm c}}(\lambda)\ge(1-1/d)/2.
\end{equation}

\begin{corollary}\label{cor:jump}
If $q_*<1/4$, write $a_*=\xi(N_{1-4q_*/3})$. Then $a_*>0$, whereas
the exponent is zero at every $q<q_*$. In nats,
\[
 Q(N_{1-4q/3})\le
 \frac{q\log(q/q_*)+(1-q)\log((1-q)/(1-q_*))}{a_*}
 \qquad(0<q<q_*).
\]
\end{corollary}
\begin{proof}
Capacity is zero at the threshold, since any strictly positive finite
coherent information persists on an open interval. Apply
Theorem~\ref{thm:dimension}. For any reliable sequence at $q$, pass the
two classical Pauli error laws at $q,q_*$ through the same stochastic
map to Bell success or failure. If their success probabilities are
$p,p_*$, then data processing gives
$n D_{\rm bin}(q\Vert q_*)\ge p\log(1/p_*)-h_2(p)$, where
$h_2$ is the binary entropy in nats. Use $p_*\le d^{-a_*}$ and let
$p$ tend to one.
\end{proof}

\section{A quantitative obstruction at the actual threshold}\label{sec:actual}

The cloning point is known, but a priori the zero of the capacity
could occur earlier. In this section we obtain a lower bound on the
length of a positive coherent-information witness in terms of distance
to the \emph{actual} threshold. The constants in the interior case
depend on the channel at that unknown point.

\subsection{From a code bound to a spectral bound}

For a block isometry $V:A\to BE$, let $h_d$ be the largest decoded
Bell probability when the joint reference-input state is arbitrary
and the reference has dimension $d$. In this subsection $A,B,E$ denote
whole blocks. We use the following elementary form of Gaussian compression.

\begin{lemma}\label{lem:compress}
Let $d\ge1$ be an integer and $R$ any finite-dimensional reference
system. The target Bell pair has Schmidt rank $d$, but $\dim R$ need
not equal $d$. Let $\psi$ be any unit vector in $R\otimes\operatorname{ran}V$.
If a unit vector $\phi$ on $RBE$ satisfies
\[
 \phi_{RE}\preceq d^{-1}I_R\otimes\sigma_E
\]
for a density matrix $\sigma_E$, then
$h_d\ge c|\langle\phi|\psi\rangle|^2$ for a numerical $c>0$.
\end{lemma}
\begin{proof}
We first recall a matrix form of the Gaussian first-moment argument.
If $\sum A_j^\dagger A_j,\sum A_j A_j^\dagger$ are both bounded by
the respective identities and $g_j$ are independent real standard
Gaussians, there is a random matrix $Z$ with
$\|Z\|_\infty\le C$ and $\mathbb E g_j Z=A_j$.
Indeed, set $L=\sum g_j A_j$. Wick's formula gives
$\mathbb E(L^\dagger L)^2\preceq3I$ and the same for $LL^\dagger$.
Two pairings use the hypotheses directly. For the crossed pairing,
apply Cauchy--Schwarz to $A_i^\dagger A_j v,A_j^\dagger A_i v$,
sum over $i,j$, and use the hypotheses again.
Clip the singular values of $L$ at four. The discarded part $H$
has both second moments bounded by $3I/16$. By Bessel's inequality
on vectors, $\mathbb E g_j H$ have both sums of squares bounded by
$3I/16$. Iterate with these coefficients after rescaling. The clipped
series converges uniformly, with bound $4/(1-\sqrt3/4)$.

Write $\psi=\sum_i |i\rangle V u_i$ and represent $\phi$ in the same
reference basis by matrices $X_i:E\to B$ of amplitudes. Work in an
eigenbasis of $\sigma_E$. Then
$\sum_i X_i\sigma_E^{-1}X_i^\dagger\preceq I/d$, by taking the
operator norm after weighting the $E$ index of the vector by
$\sigma_E^{-1/2}$. Replace $\sigma_E$ by
$\tau=(\sigma_E+\sum_i X_i^\dagger X_i)/2$ in matrix coordinates.
The last bound becomes $2I/d$ and $\sum_i X_i^\dagger X_i\preceq2\tau$.
All inverses here and below are on the support.

Apply the first-moment argument to the matrices
\[
 A_{hi}=X_i\tau^{-1/2}(\langle h|\otimes I):
          \mathbb C^d\otimes E\longrightarrow B,\qquad h=1,\ldots,d ,
\]
with the common factor $\sqrt2$ absorbed into $C$.
Use $Z^\dagger/C$ as one decoder branch, discarding its last output
and completing the other branch arbitrarily. On the unnormalized input
$d^{-1/2}\sum_{h,i}g_{hi}|h\rangle u_i$, project the successful output
onto the Bell vector times the unit vector with matrix $\sqrt\tau$
on the remaining registers. The expected amplitude is
\[
 \frac1{dC}\sum_{h,i}
 \big\langle A_{hi}(|h\rangle\otimes\sqrt\tau),V u_i\big\rangle
 =\langle\phi|\psi\rangle/C .
\]
The input has mean squared norm one. Its norm times $\sqrt{h_d}$ bounds
the modulus of the amplitude. This proves the claim.
\end{proof}

Let $\nu=\psi_B$, $\mu=\psi_E$ and let $\theta$ be any density
matrix on $E$. Measure the spectral projections of $\nu,\theta$ on
the two systems in $\psi$. With the eigenvalues denoted by $b,e$,
respectively, set
\[
 Z=\log e-\log b,\qquad \exp(sZ)=0\ \text{when }e=0,\quad s>0 .
\]
Outcomes with $b=0$ have probability zero and are omitted.
These are simultaneous measurements on disjoint systems. In the
case $\theta=\mu$ we have $\mathbb E Z=S(B)-S(E)$.

\begin{proposition}\label{prop:moment}
Suppose $M$ is nonconstant and $a=\xi(M)>0$.
For $s=a/(1+a)$, every block of $M$, every pure reference-input
state, and every $\theta$ satisfy
\begin{equation}\label{eq:moment}
 \mathbb E e^{sZ}\le1.
\end{equation}
In particular, for $A=\psi_{RB}$ and $B=I_R\otimes\nu$ one has
$\tr A^{1+s}B^{-s}\le1$.
\end{proposition}
\begin{proof}
Let $Q,T$ be spectral projections for $b,e>0$, with joint probability
$p>0$. The unit vector $\phi=QT\psi/\sqrt p$ satisfies
\begin{equation}\label{eq:bin}
 \phi_B\preceq bQ/p,\quad
 \phi_{RE}\preceq(b/p)I_R\otimes T,\quad
 |\langle\phi|\psi\rangle|^2=p .
\end{equation}
The second bound follows from the first by purity and the support on
$E$. Since $\rank T\le1/e$, Lemma~\ref{lem:compress} applies with
$d=\lfloor pe/b\rfloor$ if $pe/b\ge2$. The classical correction in
Corollary~\ref{cor:arbitrary} gives $cp\le h_d\le d^{-a}$.
Thus $p(e/b)^s\le C$, also when $pe/b<2$.
Apply this bound to tensor powers of the given experiment. The number
of pairs of distinct product eigenvalues grows only polynomially in the
power, so summing and taking roots proves \eqref{eq:moment}.
For $\theta=\mu$ the spectral sum is precisely $\tr A^{1+s}B^{-s}$
by the Schmidt decomposition across $RB:E$.
\end{proof}

We record two other interpretations for later use. For $0<s<1$,
$\alpha=1/(1-s)$ and $B=I_R\otimes\nu$,
\begin{equation}\label{eq:dualmoment}
 \sup_\theta\mathbb E e^{sZ}
 =\big\|\tr_B[(\nu^{-s}\otimes I)\psi_{BE}]\big\|_\alpha
 =\|B^{-s/2} A B^{-s/2}\|_\alpha .
\end{equation}
Here $\tr_B$ refers to the receiver system. The first equality is
Schatten duality and the second uses the two marginals of the vector
weighted by $\nu^{-s/2}$ on the receiver. A decoded Bell effect $P$
of dimension $d$ has $\tr BP=1/d$. Consequently
\begin{equation}\label{eq:bellmoment}
 \tr AP\le d^{-s}\sup_\theta\mathbb E e^{sZ}.
\end{equation}
Indeed, apply H\"older to the last norm in \eqref{eq:dualmoment} and
use $\tr(B^{s/2}P B^{s/2})^{1/s}\le\tr B P^{1/s}\le\tr BP$
by the Araki--Lieb--Thirring inequality \cite{Araki}. This argument
also works after restricting to the support of $\nu$.

\subsection{A gap proportional to the input entropy}

\begin{theorem}\label{thm:actual}
Let $M$ be nonconstant with $a=\xi(M)>0$ and set $s=a/(1+a)$.
Suppose a block $M^{\otimes n}$, with output dimension $d$, admits a
decomposition as a mixture with weight $w>0$ on complete replacement
by $I_d/d$. Then for every input $\rho$,
\begin{equation}\label{eq:strictgap}
 I_c(\rho,M^{\otimes n})\le -\frac{s}{16}w S(\rho).
\end{equation}
In particular, for $0<q_0<1/4$ with $Q(\mathcal D_{q_0})=0$ this
holds with $w=(4q_0/3)^n$. If $q_*<1/4$, a positive
coherent-information witness at $q_*-\delta$ requires
\begin{equation}\label{eq:inner-length}
 n\ \ge\
 \frac{\log(1/\delta)-\log\log(1/\delta)-O_{q_*}(1)}
      {\log(3/(4q_*))}
 \qquad (\delta\downarrow0).
\end{equation}
\end{theorem}
\begin{proof}
Purify $\rho$ with a reference $R$ and write $\lambda=\psi_R$,
$A=\psi_{RB}$ and $B=I_R\otimes\nu$ as before. By hypothesis
\[
 A\succeq (w/d)\lambda\otimes I_d,\qquad B\succeq (w/d)I .
\]
Restrict $R$ to the support of $\lambda$, so that $A,B$ are
positive definite. Let $a_i$ be the eigenvalues of $A$ in
decreasing order, let $b_j$ be the eigenvalues of $B$, and write
$u_{ij}$ for the squared overlaps of the corresponding eigenvectors.
For $x>0$ define
\[
 f(x)=
 \begin{cases}
 (x^s-1)/s-\log x,&x\le1,\\
 0,&x>1.
 \end{cases}
\]
This function is nonnegative and convex, since its left derivative
at one is zero and
$f''(x)=[1-(1-s)x^s]/x^2$ on $(0,1)$.
By \eqref{eq:moment}, with $\theta=\mu$,
\[
 -I_c\ge \sum_{i,j}a_i u_{ij} f(a_i/b_j).
\]

Write $\lambda_k$ for the eigenvalues of $\lambda$ in decreasing
order and partition the indices $i$ into consecutive groups $I_k$
of size $d$. The operator lower bound on $A$ implies
$a_i\ge (w/d)\lambda_k$ for $i\in I_k$. Put
\[
 r_k=\frac1d\sum_{i\in I_k,j}u_{ij}\frac{a_i}{b_j}.
\]
These numbers form a probability distribution, since
$\sum_k r_k=\tr(AB^{-1})/d=1$.
Jensen's inequality gives
\[
 -I_c\ge w\sum_k\lambda_k f(r_k).
\]

For completeness, $z_k=\exp[-16 f(r_k)/s]$ satisfy
$\sum_k z_k\le1$. Indeed, for $x\le1/2$ one has
$f(x)\ge(s\log 2/4)\log(1/x)$, whereas for $1/2\le x\le1$
one has $f(x)\ge s(1-x)^2/4$. The first bound follows from
the monotonicity of $f(e^{-u})/u$ for $u>0$, and both use
$e^{-v}-1+v\ge v^2/4$ for $0\le v\le\log 2$.
Thus $z_k\le r_k^2$ when $r_k\le1/2$.
If one entry is $1-\delta>1/2$, its contribution is at most
$e^{-4\delta^2}\le1-\delta^2$, and the other entries contribute
at most $\delta^2$ in total.
With $Z_0=\sum_k z_k\le1$, we have
$-\sum_k\lambda_k\log z_k=S(\lambda)+D(\lambda\Vert z/Z_0)-\log Z_0$.
The Gibbs inequality yields
\[
 \sum_k\lambda_k f(r_k)\ge \frac{s}{16}S(\lambda).
\]
This proves \eqref{eq:strictgap}.

For the depolarizing channel, the symmetric-side capacity is positive
at $q_0$ by Theorem~\ref{thm:assisted} below and monotonicity under
postprocessing. Thus Theorem~\ref{thm:dimension} gives $a>0$.
The stated $w$ follows by expanding the mixture with replacement.

The finite-witness characterization gives $Q(\mathcal D_{q_*})=0$ since
positivity is open. The channel at $q_*-\delta$
contains a fraction $p=(1-\delta/q_*)^n$ of the original block
channel by comparison of the Pauli probabilities. The remaining
channel preserves the reference marginal. By concavity of conditional
entropy and $I_c\le S(\lambda)$ on the remainder, positivity requires
\[
 1-p>p(s/16)(4q_*/3)^n .
\]
For $n=O(\log(1/\delta))$ use $1-p\le n\delta/q_*$ and $p\to1$
and take logarithms. Larger lengths already satisfy
\eqref{eq:inner-length}.
\end{proof}

\subsection{The response to a decrease in the noise}\label{sec:response}

A positive witness approaching an interior threshold can have
arbitrarily small input entropy. An estimate with an additive Taylor
error independent of the input then gives little information.
We next control the error relative to the actual first derivative.

Assume $q_0=q_*<1/4$ and write $t_0=1-4q_0/3$. For an input $\sigma$
on $n$ sites take a purification, restrict the reference to the support
of its marginal and set
\[
 A=\omega_{RB},\quad \rho=\omega_B,\quad B_0=I_R\otimes\rho,\qquad
 F=-I_c(\sigma,\mathcal D_{q_0}^{\otimes n}) .
\]
The output here is at $q_0$, and $B$ denotes all receiver sites.
Both $A$ and $B_0$ are positive definite by complete replacement.
For a Pauli word $P$ acting on the receiver define
\[
 G(P)=D(PAP\Vert A)-D(P\rho P\Vert\rho),\qquad
 J=\sum_{i=1}^n\ \sum_{P=X_i,Y_i,Z_i}G(P).
\]
We suppress the identity on the reference. Every summand is
nonnegative by data processing. Define a tail of the receiver
spectrum using any eigenbasis $\rho=\sum_j y_j|j\rangle\langle j|$,
\[
 T_L(P)=\sum_{|\log y_j-\log y_k|>L}
                   y_k|\langle j|P|k\rangle|^2 .
\]
It is independent of the choice of basis within each eigenspace.

\begin{theorem}\label{thm:response}
With constants depending only on $q_0$, for $0\le n\epsilon\le c$,
\begin{equation}\label{eq:response}
 \left| I_c(\sigma,\mathcal D_{q_0-\epsilon}^{\otimes n})
             +F-\frac{\epsilon}{3t_0}J\right|
       \le C n\epsilon^2 J .
\end{equation}
For each one-site Pauli and every $L\ge0$,
\begin{equation}\label{eq:response-tail}
 G(P)\le C\min\{F^{2/3},\ \exp(L)F+T_L(P)\}.
\end{equation}
Consequently a positive witness in this range has
$F\le C(n\epsilon)^3$, and its coherent information is at most
$C(n\epsilon)^3$. If $T_L(P)=0$ for every one-site Pauli, a positive
witness requires $n\epsilon\ge c\exp(-L)$. In particular, for $\epsilon>0$, every positive
coherent-information witness diagonal in a stabilizer basis requires
\begin{equation}\label{eq:inverse}
 n\ge c'/\epsilon .
\end{equation}
For unrestricted inputs, the bound $n_{\min}(\epsilon)=\Omega(1/\epsilon)$
on the first positive length is equivalent to
$\sup_{n,\sigma:\, F>0} J/(nF)<\infty$.
\end{theorem}

\begin{proof}
\emph{A positive remainder.}
Write $\mathcal C(X)=D(X\Vert I_R\otimes X_B)$ for a positive
definite state, with $X_B=\tr_R X$. Its remainder after subtracting
the affine approximation at $A$ is
\[
 \mathcal R_A(X)=D(X\Vert A)-D(X_B\Vert\rho).
\]
Use left and right multiplication to define the positive operator on
Hilbert--Schmidt space
$\mathcal K_{X,u}=L_X+uR_{I_R\otimes X_B}$, where
$L_D(Y)=DY$ and $R_D(Y)=YD$. Put
$Z_u=\mathcal K_{A,u}^{-1}A$. For $\|Y\|_{\mathcal K}^2=
\langle Y,\mathcal K Y\rangle$ one has
\begin{equation}\label{eq:linres}
 \mathcal R_A(X)=
 \int_0^\infty\|X-\mathcal K_{X,u}Z_u\|_{\mathcal K_{X,u}^{-1}}^2
 \,\frac{du}{u}.
\end{equation}
Indeed, integrate $\langle X,\mathcal K_{X,u}^{-1}X\rangle-
\tr X/(1+u)$ against $du/u$ to obtain $\mathcal C(X)$, by expanding
in the two eigenbases. The first term is the maximum over $Z$ of
$2\Re\langle X,Z\rangle-\langle Z,\mathcal K_{X,u}Z\rangle$.
The value at the optimizer for $A$ is linear in $X$ and gives the
tangent. Completing the square gives \eqref{eq:linres}.

For a word $W$ of weight $k$ write $A_W=WAW$. The error probabilities
give $K^{-k}A\preceq A_W\preceq K^k A$ with $K=3(1-q_0)/q_0$.
By covariance, $G(W)=\mathcal R_A(A_W)$ is the integral of
$\|WZ_uW-Z_u\|_{\mathcal K_{A,u}}^2$ against $du/u$.
Telescoping the conjugations by its $k$ single-site factors $P_j$
and using the same order bounds on each prefix gives
\[
 G(W)\le k K^k\sum_{j=1}^k G(P_j).
\]

Put $h=\epsilon/t_0$. The new joint output is
$A'=\sum_W c_W A_W$ with $c_W=(1+h)^{n-k}(-h/3)^k$, by composition
of depolarizing maps. The sum of the coefficients is one, and
$A'\succeq(1-\epsilon/q_0)^n A$ by the original probabilities.
The residual inside the norm in \eqref{eq:linres} is linear in $X$.
Consequently
\[
 \mathcal R_A(A')\le C
 \left(\sum_{W\ne I}|c_W| K^{|W|/2}\sqrt{G(W)}\right)^2 .
\]
For fixed $k\ge1$ the sum of $G(W)$ over words of weight $k$ is
at most $k K^k3^{k-1}\binom{n-1}{k-1}J$. Summing the binomial
series gives
\[
 \sum_{W\ne I}|c_W|K^{|W|}\le Cnh,\quad
 \sum_{W\ne I}|c_W|G(W)\le ChJ,\quad
 \sum_{|W|\ge2}|c_W|G(W)\le Cnh^2J.
\]
Cauchy--Schwarz now bounds the remainder by $Cnh^2J$.
Since $\mathcal C(A_W)=\mathcal C(A)$, the linear term on $A_W-A$
is $-G(W)$. The weight-one contribution is
$h(1+h)^{n-1}J/3=hJ/3+O(nh^2J)$. This proves \eqref{eq:response}.

\emph{A comparison on the two matrix spaces.}
Fix a single-site Pauli $P$. On Hilbert--Schmidt space let
$\mathcal M_A=L_A R_{A^{-1}}$ and $Y_A=\log\mathcal M_A$, with
the same notation for $\rho$. The isometry
$V(X\sqrt\rho)=(I_R\otimes X)\sqrt A$ satisfies
$V^\dagger\mathcal M_A V=\mathcal M_\rho$, by taking the partial
trace in the quadratic form. Put $v=P\sqrt\rho$, $w=Vv$ and
\[
 \mathcal B(f)=f(Y_A)w-Vf(Y_\rho)v,\quad
 f_x(y)=(1+\exp(y-x))^{-1},\quad R_x=\mathcal B(f_x).
\]
For the difference $J_x=\langle w,f_x(Y_A)w\rangle-
\langle v,f_x(Y_\rho)v\rangle$, completion of the square for
$(I+\exp(-x)\mathcal M_A)^{-1}$, restricting the trial vector to
$\operatorname{ran}V$, gives
\begin{equation}\label{eq:twosides}
 J_x=\|R_x\|_2^2+\exp(-x)\|R_{-x}\|_2^2 .
\end{equation}
In fact the second squared norm is
$\|\mathcal M_A^{1/2}R_x\|_2^2$. The antilinear map
$\mathfrak S_A(X\sqrt A)=X^\dagger\sqrt A$ has this same norm on
every vector, intertwines with $V$ and changes $Y_A$ to $-Y_A$.
As $P=P^\dagger$ and $f_x(-y)=1-f_{-x}(y)$,
$\mathfrak S_A R_x=-R_{-x}$. In particular $J_{-x}=\exp(x)J_x$.
Integrating $f_x(y)-f_x(0)$ in $x$ gives $-y$. Hence
\begin{equation}\label{eq:modloss}
 G(P)=\int_{\mathbb R}J_x\,dx
     =\int_{\mathbb R}(1+\exp x)\|R_x\|_2^2\,dx .
\end{equation}

Let $Z$ have the law in Section~\ref{sec:actual} for the actual
environment marginal. Its mean is $-F$. From \eqref{eq:moment},
\[
 \mathbb E\min\{Z^2,|Z|\}\le C F
\]
by bounding $\exp(sZ)-1-sZ$ below. For $g(t)=\mathcal B(e^{\ii t\,\cdot})$
we have
\begin{equation}\label{eq:moddiff}
 \|g(t)\|_2^2\le 2(K+1)\mathbb E|e^{\ii tZ}-1|^2
       \le C(|t|+t^2) F .
\end{equation}
Indeed, with $D_t=A^{\ii t}-B_0^{\ii t}$, one has
$g(t)=(D_t P A^{-\ii t}+B_0^{\ii t}P D_{-t})\sqrt A$.
Use $PAP\preceq K A$ on the first term and expand the squares of
$D_{\pm t}\sqrt A$ in the two eigenbases.

We use two consequences of \eqref{eq:moddiff}. For a smooth
function $f$ with integrable first and third derivatives,
\begin{equation}\label{eq:modmult}
 \|\mathcal B(f)\|_2\le C\sqrt F(\|f'\|_1+\|f'''\|_1).
\end{equation}
To see this, expand $f(y)-f(0)$ by Fourier inversion of $f'$.
The integrand for the difference is
$\widehat{f'}(t)g(t)/(\ii t)$ up to the Fourier normalization.
Use \eqref{eq:moddiff} at zero and two integrations by parts at
infinity. Also,
\begin{equation}\label{eq:modint}
 \int_{\mathbb R}\|R_x\|_2^2\,dx\le C F .
\end{equation}
By Plancherel this integral equals
$(2\pi)^{-1}\int|\widehat{f_0'}(t)|^2\|g(t)\|_2^2\,dt/t^2$.
Use the first bound in \eqref{eq:moddiff} before integrating.
For $|Z|\le1$ use $|e^{\ii tZ}-1|\le |tZ|$ and $f'_0\in L^2$.
For $|Z|>1$ use boundedness of $\widehat{f_0'}$ and
$\int\min(4,t^2 Z^2)\,dt/t^2=O(|Z|)$.

\emph{The fractional power.}
Both $f_x$ and $\sqrt{f_x}$ satisfy \eqref{eq:modmult} with uniform
derivative norms. Each vector in $\mathcal B(\sqrt{f_x})$ has norm
at most $\sqrt K\exp(x/2)$, since $f_x(y)\le\exp(x-y)$ and
\[
 \langle w,\mathcal M_A^{-1}w\rangle
  =\tr A^2 PA^{-1}P\le K
\]
and similarly for $\rho$. The difference of their squared norms is
$J_x$. Thus by \eqref{eq:twosides} and \eqref{eq:modmult}, for $x<0$,
\[
 0\le J_x\le C\min\{\exp(-x)F,\exp(x/2)\sqrt F\}.
\]
Use $J_{-x}=\exp(x)J_x$ and split the integral at $x=(\log F)/3$
when $0<F<1$. This gives $G(P)\le CF^{2/3}$. For $F\ge1$ use
$G(P)\le\log K$, and $F=0$ follows directly.

\emph{A tail bound involving the receiver alone.}
Take an even smooth cutoff $0\le\chi\le1$, equal to one for $|y|\le L$
and zero for $|y|\ge L+1$, with fixed transition profiles. We can
increase $L$ to one if necessary. Put $w_h=(1-\chi(Y_A))w$,
$v_h=(1-\chi(Y_\rho))v$. By \eqref{eq:modmult},
$\|w_h\|_2^2\le C(F+T_L(P))$ and $\|v_h\|_2^2\le T_L(P)$.
Evenness gives $\mathfrak S_A w_h=w_h$. Thus
\[
 \int_{\mathbb R}\exp x\,\|(1-f_x(Y_A))w_h\|_2^2\,dx
 =\langle w_h,\mathcal M_A w_h\rangle=\|w_h\|_2^2 ,
\]
by the scalar integral, and likewise for $v_h$.
For $x>L+2$, the first and third derivatives of
$(1-f_x)\chi$ have $L^1$ norm at most $C\exp(L-x)$. Use
$\mathcal B(1)=0$ to decompose
\[
 -R_x=(1-f_x(Y_A))w_h-V(1-f_x(Y_\rho))v_h+
                   \mathcal B((1-f_x)\chi).
\]
The last term contributes at most $C\exp(L)F$ to the weighted
integral on $x>L+2$ by \eqref{eq:modmult}. For the rest of
\eqref{eq:modloss} use \eqref{eq:modint}. This proves
\eqref{eq:response-tail}.

\emph{Consequences.}
For $n\epsilon$ small the coherent information is at most
$-F+C\epsilon J$. The first bound in \eqref{eq:response-tail}
gives $-F+Cn\epsilon F^{2/3}$, proving both cubic estimates.
The second yields the length bound when the tails vanish.
A stabilizer basis is a common eigenbasis of a maximal commuting
Pauli group. Pauli conjugations permute its vectors up to phase,
so the receiver stays diagonal. The order bound on $P\rho P$ gives
$T_{\log K}(P)=0$. Local unitary covariance also covers inputs
diagonal in a fixed tensor product of single-site bases.

Finally $F>0$ for every mixed input by \eqref{eq:strictgap}, and pure
inputs have zero coherent information for every noise parameter.
A uniform bound on $J/(nF)$ implies the reciprocal length bound by
\eqref{eq:response}. If this ratio is unbounded, take a sequence
on which it diverges and set $\epsilon=6t_0F/J$. Then
$n\epsilon\to0$ but the coherent information equals $F+o(F)>0$.
This proves the equivalence.
\end{proof}

\subsection{Why the spectral tail enters}

The proof of the fractional power in \eqref{eq:response-tail} used
only the moment bound for a single state, its marginal and a bound
on the effect of one conjugation. These hypotheses alone cannot
give a linear estimate, even in fixed dimension.

\begin{proposition}\label{prop:tailsharp}
Fix $0<s<1$. Among positive definite states $A$ with
$\rho=\tr_R A$, $B_0=I_R\otimes\rho$,
$\tr A^{1+s}B_0^{-s}\le1$ and Hermitian receiver unitaries $P$
satisfying $PAP\preceq K A$ for a fixed sufficiently large $K$,
there is no uniform bound $G(P)\le C F^\alpha$ for any
$\alpha>2/3$. Here $F=S(A)-S(\rho)$.
\end{proposition}
\begin{proof}
Take two three-dimensional registers with bases $0,1,2$ and $h,x,y$.
Write $[v]=|v\rangle\langle v|$. For $a\downarrow0$ put
$z=a^\beta$ with $0<\beta<1$, and define
\[
 v=\sqrt z\,|1x\rangle+\sqrt{1-z}\,|2y\rangle,\quad
 A_0=[0h]+a[0x]+a[v]+a^2z[1h]+a^3z I,\quad A=A_0/\tr A_0 .
\]
Use $P$ with matrix
$\left(\begin{smallmatrix}\sqrt{1-a}&\sqrt a&0\\
 \sqrt a&-\sqrt{1-a}&0\\0&0&-1\end{smallmatrix}\right)$.
To check the order bound, use the eigenbasis containing $v$ and
$v_\perp=\sqrt{1-z}|1x\rangle-\sqrt z\,|2y\rangle$.
On the ordered triple $v,|1h\rangle,v_\perp$ the eigenvalue scales
are $a,a^2z,a^3z$. The off-diagonal entries at $(1,2),(2,3),(1,3)$
are respectively $O(\sqrt{az}),O(\sqrt a),O(a\sqrt z)$.
On $|0h\rangle,|0x\rangle$ the mixing entry is $\sqrt a$.
All remaining invariant blocks are scalar for $A_0$.
Thus $\|A_0^{-1/2}P A_0^{1/2}\|_\infty$ is bounded.

The unnormalized receiver eigenvalues $r_h,r_x,r_y$ are
$1+a^2z,a(1+z),a(1-z)$ plus $3a^3z$ each. Expanding in these two
bases gives
\begin{align*}
 F &=a[(1+z)\log(1+z)+(1-z)\log(1-z)]+o(az^2)\sim az^2,\\
 \tr A^{1+s}B_0^{-s}-1
 &=a[(1+z)^{1-s}+(1-z)^{1-s}-2]+o(az^2)
   \sim -s(1-s)az^2 .
\end{align*}
Indeed the discarded terms before normalization are
$O_s(a^2z|\log a|)=o(az^2)$, and the normalizing factor tends to one.
The reference sector $0$ and its complement are preserved by $P$.
Keeping only the former in the joint relative entropy gives
\[
 G(P)\ge \frac{a}{\tr A_0}
 \left[(1-a)\log\frac{1+a^3z}{a+a^3z}-(r_h-r_x)\log(r_h/r_x)\right]\sim az .
\]
The first logarithm differs from $\log(1/a)$ by $O(a^2z)=o(z)$.
For any $\alpha>2/3$ take $\beta$ sufficiently close to one that
$1+\beta<\alpha(1+2\beta)$.
\end{proof}
This construction does not realize the joint state as the output of a
block of the depolarizing channel. In particular it does not decide the
growth of $n_{\min}$ for unrestricted inputs.

\section{Entanglement fidelity at the cloning point}\label{sec:fidelity}

Even a small constant Bell probability restricts the message dimension
at the cloning point. We obtain a logarithmic bound in blocklength by
comparing the two orders of multiplication in Section~\ref{sec:reverse}.
The two contraction regions below meet tangentially at $t=t_{\rm c}$.
Inverting the complex parameter turns the narrow region between them
into a strip of bounded width.

\begin{theorem}\label{thm:logclone}
There are absolute $c,C,s_0,\Delta_0>0$ such that for
$0\le\Delta\le\Delta_0$, $0<s\le s_0$, $d\ge2$ and $n\ge1$,
the largest decoded Bell probability $h_d$ and every spectral experiment
of Section~\ref{sec:actual} for $N_t^{\otimes n}$ satisfy
\begin{equation}\label{eq:logclone}
 \max\{\log h_d+s\log d,\ \log\sup_\theta\mathbb E\exp(sZ)\}
 \le Cns\exp\bigl(-c/\max\{s,\sqrt\Delta\}\bigr).
\end{equation}
In particular, at $q=1/4$, every code with $2\le d\le 2^n$ satisfies
\begin{equation}\label{eq:logcloneF}
 F_e\le \exp\left(-\frac{c\log d}{\log(\mathrm e n/\log d)}\right).
\end{equation}
Thus a Bell probability bounded away from zero implies
$\log d=O(\log n)$.
\end{theorem}

\begin{proof}
Write $\Phi=N_t^*$ for one site and include $P_0=I$ in the Pauli basis.
Use the block matrices
\[
 G_{ij}=\Phi(P_iP_j),\qquad K_{ij}=\Phi(P_i)\Phi(P_j).
\]
Write $\Gamma$ for transposition of the Pauli indices only.
On the three nonidentity slots put $\Pi=[P_iP_j]_{i,j=1}^3/3$,
$v_0=1-t$ and $v_1=(1-t)(1+3t)$. Then $\Pi$ is a projection and
$G-K=v_0(I-\Pi)+v_1\Pi$ on those slots, with zero identity row and
column. Define
\[
 J(x)=K+(1-x)\bigl[v_0(I-\Pi)-v_1\Pi\bigr],
\]
extending the bracket by zeros. In particular $J(1)=K$.
Subtracting the identity column times $\Phi(P_j)$ from column $j$
and making the adjoint row operations reduces $G$ to diagonal blocks
$I,v_0 I,v_1 I$ and $K$ to the identity slot alone. Hence
\[
 \|G^{-1/2}J(x)G^{-1/2}\|_\infty\le1\qquad (|1-x|\le1).
\]
For $J(x)^\Gamma$ the identity row and column stay fixed. Since
$\Pi^\Gamma=2I/3-\Pi$, the same reduction gives normalized nonidentity
blocks
\[
 \frac{2t^2+(1-x)(v_0-2v_1)/3}{v_0},\qquad
 \frac{-4t^2+(1-x)(4v_0+v_1)/3}{v_1}.
\]
At $t=t_{\rm c}$ these are $1+5x/3$ and $-1-7x/9$.
Thus for a sufficiently large absolute $A$ the reversed norm is at
most one whenever $|x|\le1$ and
$\Re x\le-A(|x|^2+\Delta)$, by squaring the moduli.

Fix a unit vector $u$ and a contraction $X=\sum_I x_I P_I$ on the
block. With $\Psi=\Phi^{\otimes n}$, put
\[
 a=\langle u|\Psi(XX^\dagger)|u\rangle,\qquad
 f(x)=\sum_{I,H}\overline{x_I}x_H
              \langle u|[J(x)^{\otimes n}]_{IH}|u\rangle .
\]
The normalized norm bound tensorizes. Testing on
$(x_I)_I\otimes u$ gives $|f|\le\langle u|\Psi(X^\dagger X)|u\rangle
\le1$ on the first disk. The reversed bound gives $|f|\le a$ in
the second region by conjugating the coefficient vector. We may take
$a>0$, since for $a=0$ the polynomial vanishes identically.

Take $0<r\le r_0$ small and $\Delta\le c_0r^2$ with $c_0$ sufficiently
small. We claim
\[
 \log|f(x)|\le Cn\exp(-c/r)\qquad (|x|\le r).
\]
On $|x|=r$ only the arcs $|\Re(1/x)|\le B$ need attention, for a
large fixed $B$. In the variable $w=1/x$ use the two rectangles
\[
 |\Re w|\le B,\qquad 1/(2r)\le\pm\Im w\le 2/r .
\]
On the right vertical sides $|1-x|\le1$. On the left vertical sides
$\Re x=-B|x|^2$ and $|x|\ge r/3$, so the reversed bound applies.
On the horizontal sides the normalized one-site norm is bounded by
an absolute constant, giving $\log|f(1/w)|\le Cn$.
At the indicated arcs the horizontal sides have harmonic measure
at most $C\exp(-c/r)$, by the sine series for a strip of width $2B$
at distance at least $c/r$ from its end. Subharmonicity and then the
maximum principle prove the claim.

On the arc $\Re x\le-r/2$ of $|x|=r$ we also have $|f|\le a$.
The Poisson kernel of that circle gives this arc a fixed positive
weight throughout $|x|\le r/2$. Hence there
$\log|f|\le c\log a+Cn\exp(-c/r)$. Now average on $|1-x|=1$ at
its center. Select a subarc of normalized length $cr$ in
$|x|\le r/2$, and the remaining boundary has $|f|\le1$. We obtain
\begin{equation}\label{eq:finiteReverse}
 \|\Psi(X)u\|^2=f(1)
 \le \exp\bigl(Cnr\exp(-c/r)\bigr)\,a^{c'r}.
\end{equation}

For completeness, write a decoder isometry as $\sum_i|i\rangle\otimes D_i$
and a pure reference-input vector as $\sum_i\sqrt{p_i}|i\rangle u_i$,
with each $u_i$ normalized. Apply \eqref{eq:finiteReverse} to
$D_i^\dagger D_j$ at $u_j$. Since $D_jD_j^\dagger\preceq I$,
the corresponding $a$ is at most
$a_{ij}=\langle u_j|\Psi(D_i^\dagger D_i)|u_j\rangle$.
Put $\lambda=c'r/2$ and $L=Cnr\exp(-c/r)$. The Bell probability is
at most
\[
 \frac{\exp(L)}d\sum_{i,j}\sqrt{p_i p_j}\,a_{ij}^{\lambda}
 \le \exp(L)d^{-\lambda},
\]
by Cauchy--Schwarz in $i$, $\sum_i a_{ij}=1$ and $2\lambda\le1$.
This holds for arbitrary mixed inputs by linearity.

For the spectral bound use \eqref{eq:bin} and Lemma~\ref{lem:compress}
with $d=\lfloor pe/b\rfloor$ when $pe/b\ge2$. They give
$p(e/b)^{\lambda/(1+\lambda)}\le C\exp(L/(1+\lambda))$, also
when $pe/b<2$. Apply this to tensor powers of the experiment, sum
over the polynomially many spectral pairs and take roots as in
Proposition~\ref{prop:moment}. Thus both estimates hold at exponent
$\lambda/(1+\lambda)$ with log cost at most $L$.
Take $r=C_0\max\{s,\sqrt\Delta\}$ with $C_0$ sufficiently large
and $s_0,\Delta_0$ sufficiently small. Reduce the exponent to $s$
by H\"older for the moment and by $h_d\le1$ for the Bell probability,
reducing the log cost by the same factor. Indeed, with
$s'=\lambda/(1+\lambda)$,
$\log h_d+s\log d\le(s/s')(\log h_d+s'\log d)$.
This proves
\eqref{eq:logclone}. At $\Delta=0$ take
$s=c_2/\log(\mathrm e n/\log d)$ with $c_2$ sufficiently small
to obtain \eqref{eq:logcloneF}.
\end{proof}

For $d>2^n$ one can use a small fixed $s$ in \eqref{eq:logclone}
at $\Delta=0$, giving $h_d\le d^{-s/2}$. The bound applies even to
target fidelities below $1/2$. The remaining logarithm in
\eqref{eq:logcloneF} prevents us from concluding $\xi(N_{t_{\rm c}})>0$.
A length-independent power law at some $t>t_{\rm c}$ would imply
$q_*<1/4$ by Theorem~\ref{thm:dimension}.

\section{Comparing observables on the two outputs}\label{sec:strip}

We next study the scale on which a block can first have positive coherent
information. In this part set
\[
 \Delta=t-t_{\rm c}\ge0,\qquad t_{\rm c}=2/3 .
\]
All estimates are local in $t$ near $t_{\rm c}$. Letters $c,C$ denote
positive absolute constants whose values may change from line to line.
For positive matrices $\asymp$ denotes comparison in both directions in
the positive semidefinite order. We keep all memory dimensions arbitrary.

\subsection{Two lifts of a Pauli observable}

Put $P_0=I$ and write $p_0=(1+3t)/4$, $p_1=p_2=p_3=(1-t)/4$. With
$|j\rangle_{CF}=(P_j\otimes I)|\Phi_2\rangle$ take
\[
 V|a\rangle=\sum_{j=0}^3\sqrt{p_j}\,P_j|a\rangle_B|j\rangle_{CF}
 =(\sqrt{p_0}-\sqrt{p_1})|a\rangle_B|\Phi_2\rangle_{CF}
       +2\sqrt{p_1}|a\rangle_C|\Phi_2\rangle_{BF}.
\]
The second equality follows from $\sum_j P_j\otimes P_j=2\,\mathrm{SWAP}$.
At $t_{\rm c}$ the two coefficients agree. Tracing to $C$ gives the
depolarizing parameter $\gamma=1-(\sqrt{p_0}-\sqrt{p_1})^2$.
On the environment $E=CF$ define, for $1\le j\le3$,
\[
 C_j=(t/\gamma)P_{j,C},\qquad
 (M_j)_{ab}=\sqrt{p_a/p_b}\,\tr(P_bP_jP_a)/2 .
\]
Then $M_j V=P_{j,B} V$, and the compressions by $V$ of $C_j,M_j,M_j^\dagger$
are all $tP_j$. In particular every lift
\begin{equation}\label{eq:lift}
 Y_j=C_j+u(M_j-C_j)+v(M_j^\dagger-C_j)
\end{equation}
has the correct compression, even for complex $u,v$.

For a triple $D$ of observables use the block Gram matrix
$\mathsf G(D)=[V^\dagger D_i^\dagger D_j V]_{i,j=1}^3$.
Write $P$ for the triple on $B$ in this notation. By covariance
the differences $\mathsf G(Y)-\mathsf G(P)$ are scalar on the two
eigenspaces of $H=[P_iP_j]$ with eigenvalues $0,3$. Indeed rotations
act on the Pauli index by spin one and on the input by spin one half.
The two summands have multiplicity one. Equivalently the blocks have
form $a\delta_{ij}I+bP_iP_j$. At $t=t_{\rm c}$ the two excesses are
\begin{equation}\label{eq:sectors}
 (|1+4v|^2-1)/3,\qquad |1-2u+2v/3|^2-1.
\end{equation}
For clarity, substitution of the Bell entries above gives the following
cross Grams of $(C,M-C,M^\dagger-C)$ on the two sectors:
\[
 \begin{pmatrix}1/3&0&4/3\\0&0&0\\4/3&0&16/3\end{pmatrix},
 \qquad
 \begin{pmatrix}7/3&-2&2/3\\-2&4&-4/3\\2/3&-4/3&4/9\end{pmatrix}.
\]
The comparison for the adjoint triple interchanges $u$ and $v$ and
conjugates both. On bounded sets of coefficients the changes from
\eqref{eq:sectors} are $O(\Delta)$. All coefficients of these real quadratic
forms are smooth in $t$. The forms are invariant under simultaneous
complex conjugation of $u,v$, since conjugating the computational basis
changes the sign of the Pauli $Y$ slot on both sides and preserves $H$.

\subsection{The two boundary norms}

Use the transform $\widehat Z(z)=\int_{\mathbb R}e^{-zx}Z(x)\,dx$ on the
strip $0\le\Re z\le1/2$. We label its boundaries by $R$ at $z=\ii\xi$
and $L$ at $z=1/2+\ii\xi$, according to right and left multiplication in
a quadratic form. In particular these labels do not describe their
geometric order. Given memory operators $Z_j(x)$ and positive weights
$\rho,\sigma$ on the memory, write
\begin{align}
 n_R(\xi)^2&=\sum_j\|\widehat Z_j(\ii\xi)\sqrt\rho\|_2^2,\qquad
 n_L(\xi)^2=\sum_j\|\sqrt\sigma\,\widehat Z_j(1/2+\ii\xi)\|_2^2 ,
 \label{eq:norms}\\
 \int (n_R^2+n_L^2)\frac{d\xi}{2\pi}
 &=\int\sum_j(\|Z_j\sqrt\rho\|_2^2+
             e^{-x}\|\sqrt\sigma Z_j\|_2^2)\,dx .\nonumber
\end{align}
A bounded analytic choice of $u,v$ in \eqref{eq:lift} defines the
environment field by transform $\sum_jY_j(z)\otimes\widehat Z_j(z)$.
Both boundary values give the same field by inversion, with the second
weighted by $e^{-x/2}$. This follows first by contour translation after
multiplication by $e^{\epsilon z^2}$ and then by $L^2$ convergence on
both boundaries. We work on the supports of the weights. For the
fields used below one can first truncate in $x$, apply this argument,
and pass to the limit in the two weighted norms by Plancherel.

Suppose a quadratic cost is evaluated in physical states on the site
and memory, with memory marginals $\rho$ for right multiplication and
$\sigma$ for left multiplication. A Gram excess at most $a_R(\xi) I$
on the first line and adjoint Gram excess at most $a_L(\xi)I$ on the
second bounds the excess integrated cost by
\begin{equation}\label{eq:excess}
 \int (a_R n_R^2+a_L n_L^2)\frac{d\xi}{2\pi}.
\end{equation}
For instance on the first line expand the squared norm and compress the
site by $V$. The resulting block form acts on the three vectors obtained
by applying $\widehat Z_j$ to a purification of the site input and
memory. On the second line apply the same argument to the adjoint
operators. Terms paired with an identity on the site, and linear terms
from physical tangents, agree before and after the lift by compression.

\begin{lemma}\label{lem:shortlift}
There are absolute constants $K,c_0,\eta_0>0$ such that for
$0<\eta\le\eta_0$, $\Delta\le c_0\eta^2$, and $L=1/(K\eta)$, one
may take on both boundaries
\begin{equation}\label{eq:shortlift}
 a_j(\xi)=-c\eta^2+C\eta^2\ind_{\{|\xi|>L\}},\quad j=R,L .
\end{equation}
\end{lemma}
\begin{proof}
Take $u=-v=-\eta\tan(K\eta(z-1/4))$. Both moduli are $O(\eta)$
for $K\eta\le1/8$. On the first line $\Re u$ is positive and at
least $cK\eta^2$ for $|\xi|\le L$, by the formula
$\Re\tan(a+\ii b)=\sin(2a)/(\cos(2a)+\cosh(2b))$.
On the second line the sign reverses. In \eqref{eq:sectors} the linear
terms thus have the required sign and the squares cost $O(\eta^2)$
with a constant independent of $K$. Fix a sufficiently large $K$,
then choose $\eta_0,c_0$ small enough.
\end{proof}

\section{An exponential obstruction for unassisted blocks}\label{sec:blocks}

For two states $\rho,\sigma$ on $A^n S$ write
$D_Y=D(\rho_Y\Vert\sigma_Y)$, with the same channel applied to
both inputs and the memory $S$ retained.

\begin{theorem}\label{thm:blocks}
If $0\le\Delta(1+\log n)^2\le c$, then for every input pair
\begin{equation}\label{eq:less}
 D(N_t^{\otimes n}\rho\Vert N_t^{\otimes n}\sigma)
 \le D((N_t^c)^{\otimes n}\rho\Vert (N_t^c)^{\otimes n}\sigma).
\end{equation}
In particular every ensemble has nonpositive private information and
every input has nonpositive coherent information. At arbitrary lengths
and all sufficiently small $\Delta>0$ we have
\begin{equation}\label{eq:relative}
 D_{B^n S}\le \exp(n\epsilon_\Delta)D_{E^n S},\qquad
 \epsilon_\Delta=C\Delta\exp(-c/\sqrt\Delta).
\end{equation}
Here the same arbitrary quantum memory $S$ is kept in the two experiments.
In \eqref{eq:relative} one may independently erase each environment output
with probability at most $c_1\Delta$, retaining the erasure flags.
\end{theorem}

The exact comparison has no auxiliary memory. A positive difference of
any size, even one tending rapidly to zero, requires
$n\ge\exp(c/\sqrt\Delta)$ up to a change of constants.

\subsection{The tangent estimate on one edge}

Take a faithful input and a Hermitian traceless tangent. Denote the
induced state and tangent on a collection $Y$ of outputs by $\rho_Y,X_Y$.
Use the fixed support of the state. For $0<u<1$ write
\[
 K_Y=uL_{\rho_Y}+(1-u)R_{\rho_Y},\quad
 W_Y=K_Y^{-1}X_Y,\quad J_Y(u)=\langle X_Y,W_Y\rangle,\quad
 I_Y=\int_0^1 J_Y(u)\,du.
\]
Here $L,R$ are left and right multiplication and the pairing is
Hilbert--Schmidt. The integral is the Hessian of negative entropy, by
integration of $(ua+(1-u)b)^{-1}$ for each pair of eigenvalues.
In particular comparison of the $I$'s for arbitrary inputs and tangents
gives relative entropy comparison by integration along the line segment
with weight $1-s$ at parameter $s$. The tangent vanishes on the kernel
and its cross terms, since $-C\rho_Y\preceq X_Y\preceq C\rho_Y$ for a
finite input-dependent $C$.

For a single replacement write $S$ for the unchanged systems, including
any memory. Expand $W_{BS}=I_B W_0+\sum_jP_j U_j$. Put
\[
 M_i=\int_0^1\sum_j\|U_j\|_{K_S}^2\,du .
\]
Since $N_t$ contains a fixed proportion of complete replacement,
$\rho_{BS}\asymp I_B\otimes\rho_S$ uniformly. The upper bound also follows
from $\rho_{BS}\preceq 2I_B\otimes\rho_S$ for any qubit extension.
Consequently
\begin{equation}\label{eq:edgeM}
 I_{BS}-I_S\asymp M_i.
\end{equation}
Indeed the metric increment at fixed $u$ is the squared distance of
$W_{BS}$ to the subspace of memory observables in the $K_{BS}$ norm.
This follows by maximizing
$2\Re\langle X_Y,W\rangle-\|W\|_{K_Y}^2$. The squared distance for the
comparable flat weight is exactly twice the sum of the three squared
coefficient norms.

Put $x=\log((1-u)/u)$ and transform $Z_j=\sqrt u(1-u)U_j$ with both
memory weights equal to $\rho_S$. By \eqref{eq:norms} the integrated
boundary mass is $M_i$. Use Lemma~\ref{lem:shortlift}, dividing the
resulting field by $\sqrt u(1-u)$ and restoring $I_E W_0$, to obtain an
environment trial $W_{\rm tr}$. Let
\[
 \Lambda_i=\int_0^1\|W_{ES}-W_{\rm tr}\|_{K_{ES}}^2\,du,\qquad
 T_i=\int_{|\xi|>L}(n_R^2+n_L^2)\frac{d\xi}{2\pi}.
\]
Compression preserves the linear term, the identity cost and both
cross terms. Thus completing the environmental square and applying
\eqref{eq:excess} gives
\begin{equation}\label{eq:edge}
 I_{ES}-I_{BS}\ \ge\
 \Lambda_i+c\eta^2 M_i-C\eta^2 T_i .
\end{equation}
The remaining task is to control $T_i$ without an additive error
independent of the tangent.

\subsection{A comparison with the opposite side of a purification}

Purify the input and apply the channel isometries. In the resulting
common vector $|\psi\rangle$ represent any observable $W$ by
\[
 v(W)=(\sqrt{1-u}\,W\psi,\sqrt u\,W^\dagger\psi),\qquad
 v_Y=v(W_Y).
\]
The squared norm is the corresponding $K$-cost. For disjoint $Y,Y'$
and any observable $D$ on $Y'$ we claim that
\begin{equation}\label{eq:shift}
 \|W_Y(x\pm\ii\pi/2)-W_Y(x)\|_{K_Y(x)}^2
 \le4\|v_Y(x)-v(D)\|^2 .
\end{equation}
In a Schmidt basis for $Y$ and its full complement let $a,b$ be the
eigenvalues in the row and column of an entry $w$ of $W_Y(x)$.
Set $k=ua+(1-u)b$ and $k'=ub+(1-u)a$. Allowing a free transposed
entry $d$ of $D$ on the complement gives the minimum
\[
 \min_d (1-u)|\sqrt b\,w-\sqrt a\,d|^2+
             u|\sqrt a\,w-\sqrt b\,d|^2
 =u(1-u)(a-b)^2|w|^2/k'.
\]
The minimum is taken over the sum of the two terms. Entries outside the
Schmidt span only increase the error. On the left of \eqref{eq:shift}
the corresponding contribution is
\[
 \frac{2k u^2(1-u)^2(a-b)^2}{(1-u)^2 b^2+u^2a^2}|w|^2 .
\]
Indeed the displaced entry is $(1-u\pm\ii u)kw/((1-u)b\pm\ii ua)$
with the appropriate choice of sign. Since $u(1-u)k'\le k$ and
$k^2\le2((1-u)^2b^2+u^2a^2)$, this proves the claim.

Choose any path from $B^n$ to $E^n$ replacing one site at a time, and
also take the path of complementary choices in reverse order. The
$2n$ edges are counted with multiplicity. By \eqref{eq:edgeM} and boundedness
of the lift, passage through $I W_0$ and $W_{\rm tr}$ shows that
\[
 \int_0^1\|v_{BS}-v_{ES}\|^2du\le C(M_i+\Lambda_i).
\]
For the trial term this uses Plancherel on the two lines and the upper
bound $\rho_{ES}\preceq4I_E\otimes\rho_S$. Put
$M=\sum_i M_i$, $\Lambda=\sum_i\Lambda_i$ and
$A=(\sum_i\sqrt{M_i+\Lambda_i})^2$. Each vertex $BS$ has a disjoint
complementary vertex on the other path. By the triangle inequality in
$L^2(du)$, the squared distance between the two optimizers is at most
$CA$. This is the step that requires the absence of a common side
register.

Use the opposite optimizer for $D$ in \eqref{eq:shift}, compare with
the flat receiver weight, and discard the identity coefficient. The
norms of both shifted fields $Z$ and $e^{-x/2}Z$ are bounded in squared
integral by $C(M_i+A)$. Indeed the analytic scalar factors at the
shifted arguments are bounded in modulus by constant multiples of
their unshifted values. For each fixed state the entries of $W$ are
constant multiples of $(1+e^x)/(a+be^x)$ on the support. This justifies
contour translation in $x$ and analytic square roots on the closed
strip $|\Im x|\le\pi/2$. Plancherel gives
\[
 \int e^{\pi|\xi|}(n_R^2+n_L^2)\,d\xi\le C A,
 \qquad
 \sum_iT_i\le C n^2 e^{-\pi L}(M+\Lambda).
\]
Here $A\le 2n(M+\Lambda)$ by Cauchy--Schwarz. Taking
$\eta=c'/(1+\log n)$ with $c'>0$ sufficiently small makes
$n^2\exp(-\pi L)$ uniformly small for all $n\ge1$. Summing
\eqref{eq:edge} on both paths now gives
$2(I_{E^n}-I_{B^n})\ge\Lambda/2+c\eta^2 M$ provided
$\Delta(1+\log n)^2\le c_0(c')^2$. Integrating the Hessians proves
\eqref{eq:less}. Singular input pairs follow by simultaneous admixture
of a faithful input and a limit, by joint convexity and lower
semicontinuity of relative entropy. Average \eqref{eq:less} against
an ensemble with its mean as the second argument. This proves the
private information assertion. For a pure-state ensemble its Holevo
difference equals the coherent information of the mean.

\subsection{A relative bound with a memory}

For \eqref{eq:relative} shift the complete receiver optimizer directly.
In an eigenbasis the entries of $\sqrt u(1-u)W_{BS}$ are
\[
 X_{ij}\frac{e^x}{\sqrt{1+e^x}\,(a+be^x)} .
\]
At either shift their moduli increase by a factor of at most $2^{3/4}$.
The same holds after weighting by $e^{-x/2}$. Comparing to the flat
weight and dropping the identity coefficient gives
$T_i\le C e^{-\pi L} I_{BS}$, independently of $S$.
Choose $\eta=C_0\sqrt\Delta$ with $C_0$ sufficiently large. If the
environment is erased with probability $p\le c_1\Delta$, its metric is
$(1-p)I_{ES}+p I_S$. The loss $p(I_{BS}-I_S)$ is absorbed by the
strict term in \eqref{eq:edge} using \eqref{eq:edgeM}. The resulting
one-step inequality is $I_{BS}\le e^{\epsilon_\Delta}
((1-p)I_{ES}+p I_S)$. Integrating and replacing all $n$ sites proves
\eqref{eq:relative}.

\subsection{A reliability bound at arbitrary rates}

The comparison also controls a code that transmits only one qubit.
Write $F_e$ for its entanglement fidelity, or more generally for that
of a code with $d\ge2$.

\begin{corollary}\label{cor:reliability}
For $0<\Delta\le\Delta_0$, with $\epsilon_\Delta$ as in
\eqref{eq:relative} after a change of constants, one has
\begin{align}
 J_{B^nS}(u)&\le(1+C\Delta)\exp(n\epsilon_\Delta)J_{E^nS}(u),
                         \qquad 0<u<1 , \label{eq:pointwise}\\
 1-F_e&\ge c\exp(-n\epsilon_\Delta).                \label{eq:reliable}
\end{align}
The first inequality holds with arbitrary common memory $S$ for
every state and Hermitian tangent satisfying $-a\rho\preceq X\preceq
a\rho$ for some finite $a$. The second holds for every unassisted
encoder and decoder of dimension $d\ge2$ at the maximally mixed logical
input.
\end{corollary}
\begin{proof}
For the first bound fix $x_0=\log((1-u_0)/u_0)$, put $r=8/L$ and
write $\operatorname{sinc}(x)=\sin(x)/x$. Multiply the tangent at
each $x$ by the real scalar
\[
 v(x)=\operatorname{sinc}^2((x-x_0)/r)
               \operatorname{sech}(3(x-x_0)/4).
\]
The proof of the relative bound applies to the integrals of
$v(x)^2 J_Y(u)\,du$. This rescales the optimizers before the lift,
so there is no division at a zero of $v$. The multiplier is analytic
for $|\Im x|\le\pi/2$. On either shifted line
$|v(x\pm\ii\pi/2)|^2\le C\exp(2\pi/r-3|x-x_0|/2)$.
Each positive spectral term in $J_Y(u)|du/dx|$ is a constant times
\[
 f(x)=\frac{\exp x}{(1+\exp x)(a+b\exp x)} .
\]
Here $|(\log f)'|\le1$, $|f''|\le C f$. The shifted integral
before the Fourier tail factor is thus at most
$C\exp(2\pi/r)f(x_0)$ for this term. On the real line evenness and
Taylor's formula imply
\[
 \int v(x)^2 f(x)\,dx=(1+O(r^2)) f(x_0)\int v(x)^2\,dx ,
\]
since the last integral is comparable to $r$ and
$\int y^2\exp(|y|)v(x_0+y)^2\,dy=O(r^3)$.
The extra factor $C\exp(2\pi/r)/r$ is absorbed by $\exp(-\pi L)$.
Make every replacement with this \emph{same} weight before applying
Taylor's formula at the two endpoints. This pays the factor
$1+O(r^2)=1+O(\Delta)$ only once and proves \eqref{eq:pointwise}.

To include singular inputs replace $(\rho,X)$ by
$((1-\varepsilon)\rho+\varepsilon\tau,(1-\varepsilon)X)$ for a faithful
$\tau$. At fixed $0<u<1$ the variational formula gives joint convexity
and lower semicontinuity of $J_Y(u)$. Thus the values converge on both
outputs as $\varepsilon\downarrow0$. Domination ensures finiteness.

For a logical qubit use base $I/2$ and tangents $X/2,Z/2$, where
$X,Z$ are Pauli matrices. Apply \eqref{eq:pointwise} after the encoder.
Both encoded directions satisfy the domination condition with $a=1$.
On a purification of the encoded transmission of half a Bell pair,
$J_B^X(1/2)$ is the squared norm of the real orthogonal projection
of that vector onto the real space of vectors
$X_R H_B\psi$ with $H_B$ Hermitian. Indeed the linear pairing is
the correlation with $X_R$ and the quadratic cost is
$\langle H_B^2\rangle$. The space for $Z_R H_E\psi$ is orthogonal
to it by anticommutation. Hence $J_B^X+J_E^Z\le1$, also when an
encoder environment is discarded. Both receiver scores are at least
$(1-2(1-F_e))_+^2$, by pulling back the decoded Paulis and using
that the Bell vector is a simultaneous $+1$ eigenvector of the two
correlations. The pulled-back observables are contractions.
Writing $K=(1+C\Delta)\exp(n\epsilon_\Delta)$ gives
$1-F_e\ge1/(4(1+K))$.

Finally restrict any $d$-dimensional code to a random two-dimensional
subspace and compress its output to the same subspace, completing on
failure. For a Kraus matrix $A$ of the effective channel and subspace
projection $P$, Jensen gives
$\mathbb E|\tr PA/2|^2\ge|\tr A/d|^2$. Sum over the Kraus matrices
and select a subspace. This proves \eqref{eq:reliable}.
\end{proof}

\section{A conditional entropy comparison off the physical range}
\label{sec:defect}

We now allow the state to leave the range of $V_t$. This is necessary
in order to use the logical systems of Section~\ref{sec:energy}. It
also identifies the role of the memory in the block obstruction.
Throughout this section $B,E$ are the outputs of one site, $R,S$ are
arbitrary finite systems, and the state $\omega_{RBES}$ is unrestricted.
Put
\[
 h=\tr(I-\Pi_t)\omega,\qquad b=I(R:B|S),\qquad e=I(R:E|S).
\]
In conditional-information estimates we write $\exp$ for the exponential
to distinguish it from the scalar $e$.

\begin{theorem}\label{thm:defect}
There are positive absolute constants $c_0,\eta_0,c,C$ such that if
$0<\eta\le\eta_0$ and $0\le\Delta\le c_0\eta^2$, then
\begin{equation}\label{eq:defect}
 b-e\le C h/\eta+C\eta^2\min\{e,\exp(-c/\eta)\}.
\end{equation}
Consequently, for any $\omega$ on $n$ sites with $h=\tr G_n\omega$,
\begin{equation}\label{eq:allstate}
 S(B^n)-S(E^n)\le Ch/\eta+Cn\eta^2\exp(-c/\eta).
\end{equation}
The powers of $h$ and $e$ after optimization at the cloning point are
sharp for the single-site problem, as shown in Section~\ref{sec:sharp}.
\end{theorem}

For \eqref{eq:allstate}, purify the state on $R$ and apply
\eqref{eq:defect} with $S_i=B_{<i}E_{>i}$. The sum of $b_i-e_i$ is
$I(R:B^n)-I(R:E^n)=2[S(B^n)-S(E^n)]$. On a single physical site
$h=0$, so \eqref{eq:ss} with $S=F$ gives
\begin{equation}\label{eq:ssupper}
 Q_{\rm ss}(N_t)\le C\Delta\exp(-c/\sqrt\Delta)
\end{equation}
for small $\Delta>0$ by taking $\eta=C_0\sqrt\Delta$.

There is a second consequence of keeping the relative error in
\eqref{eq:defect}. For a logical state \eqref{eq:logical}, retain
$B_i$ with probability $p$, $E_i$ with probability $q'$ and neither
otherwise, independently across sites. Denote the resulting register,
including the choices, by $Y$. Then
\begin{equation}\label{eq:mask}
 (1+C\eta^2)p+q'\le1
 \quad\Longrightarrow\quad I(R:Y)\le Cph/\eta .
\end{equation}
Indeed the derivatives of $I(R:Y)$ in $p,q'$ are respectively the
sums of $b_i,e_i$ with the remaining sampled registers as memory,
averaged over their choices. Start at $(0,q'+(1+C\eta^2)p)$, where
$I(R:Y)=0$ by independence of $R,E^n$. Integrate along the segment
of slope $-(1+C\eta^2)$ using \eqref{eq:defect}. In particular,
losing an independent fraction $s\ge C'\Delta$ of the receivers,
with no environments retained, leaves at most $Ch/\sqrt s$ nats
for $0<s\le1$.

\subsection{A lift that agrees at frequency zero}

The lift from Lemma~\ref{lem:shortlift} compares the two costs on
the physical range. On a cross term between the range and its
orthogonal complement we need the stronger equality $Y_j(0)V=P_j V$.
At frequency zero this precludes a strict saving on the right boundary.
The next lemma quantifies how the saving returns away from zero.

\begin{lemma}\label{lem:longlift}
Write $s=|\tanh(\pi\xi)|$, $L=(K\eta)^{-1}$ and set
\[
 w_0=\frac{\eta^2s^2}{(\eta^2+s^2)^2},\qquad
 w_L=\eta\exp(-2|\xi|)+\eta^2,\qquad
 w_R=w_0+\ind_{\{s\ge\eta\}}w_L .
\]
In the range of Theorem~\ref{thm:defect}, for sufficiently large fixed
$K$, the coefficients in \eqref{eq:lift} can be chosen with
$u(0)=1,v(0)=0$ and both Gram excesses bounded as in
\eqref{eq:excess} by
\begin{equation}\label{eq:longlift}
 a_j(\xi)=-c w_j+C\eta^2\ind_{\{|\xi|>L\}},\qquad j=R,L .
\end{equation}
The coefficients are uniformly bounded on the strip and real on the
real axis. Their reflections $u(-z),v(-z)$ are uniformly bounded on
$\Re z=1/2$ and have at most simple poles at
$\arctan(\eta)/\pi,\arctan(2\eta)/\pi$ inside the strip, with residues
$O(\eta)$.
\end{lemma}

\begin{proof}
Use the functions
\begin{align*}
 h_a(z)&=a\frac{1-a\tan(\pi z)}{a+\tan(\pi z)},&
 m&=(h_\eta+h_{2\eta})/2,\\
 l(z)&=-\eta\tan(z-1/4)-\eta\tan(K\eta(z-1/4)),&
 g(z)&=l(z)-l(0)h_\eta(z),\\
 v&=c_1(h_\eta-h_{2\eta})-g,& u&=m+g+v/3 .
\end{align*}
Here $c_1$ is a small absolute constant. The formulas give the stated
analytic properties by cancellation at the poles of $\tan(\pi z)$
and $K\eta\le1/8$.

First take $\Delta=0$. On the right boundary the two quantities that
must be positive, up to positive constant factors, are
\[
 -\Re v-2|v|^2,\qquad \Re(m+g)-|m+g|^2
\]
by \eqref{eq:sectors}. Direct substitution gives
\begin{align*}
 \Re(h_{2\eta}-h_\eta)&=
 \frac{3\eta^2s^2(1-s^2)}{(\eta^2+s^2)(4\eta^2+s^2)},\\
 |h_a|^2-\Re h_a&=\frac{a^2(1+a^2)s^2}{a^2+s^2},\\
 \Re m-|m|^2&=\tfrac14|h_\eta-h_{2\eta}|^2
       -\tfrac12\sum_{a=\eta,2\eta}(|h_a|^2-\Re h_a).
\end{align*}
For $s\le s_0$, with $s_0$ a fixed small constant, both the first
difference and $|h_\eta-h_{2\eta}|^2$ are comparable to $w_0$.
Also
\begin{align}
 |g|&\le C\eta\min(s/\eta,1),\qquad
 \Re g\le C\eta\min(s^2/\eta^2,1),\nonumber\\
 \Re g&\ge c\bigl(\eta\exp(-2|\xi|)+K\eta^2\ind_{\{|\xi|\le L\}}\bigr)
                    s^2/(\eta^2+s^2). \label{eq:g}
\end{align}
For the lower bound, the real part of each tangent term in $l$,
divided by its value at zero, is
$\cos^2(a/4)/(\cos^2(a/4)+\sinh^2(a\xi))$ for $a=1,K\eta$.
This is at least $1-s^2$ and
$\Re h_\eta=\eta^2(1-s^2)/(\eta^2+s^2)$.

If $s\le A_0\eta$ for fixed large $A_0$, the two expressions with
$g$ omitted are at least $c w_0$ for small $c_1,\eta$, since the scalar
defects above are $O(s^2)$. The losses from $g$ are $O_{A_0}(\eta w_0)$,
using $|1-m|\le Cs/\eta$ in the second expression. For
$A_0\eta\le s\le s_0$, one has $|m|\le C/A_0$ and $\Re g\ge c\eta$.
Choose $A_0$ large to retain a fixed fraction of $\Re g$ and $w_0$
up to $O(\eta^2)$. For $s>s_0$ one has $|m|=O(\eta)$ and
$w_0=O(\eta^2)$, so both lower bounds are at least
$c\Re g-O(\eta^2)$. Choosing $K$ large absorbs these errors on
$|\xi|\le L$ by \eqref{eq:g}.

On the left boundary interchange $u,v$ in \eqref{eq:sectors}.
There $\Re h_{2\eta}\le\Re h_\eta\le0$, $|h_a|=O(a)$, and
\[
 \Re g\le -c\bigl(\eta\exp(-2|\xi|)+K\eta^2\ind_{\{|\xi|\le L\}}\bigr)
          +O(\eta^3).
\]
It follows by substitution that $-\Re u$ and $\Re(v-u/3)$
both dominate a fixed multiple of the parenthesized term up to
$O(\eta^2)$. All squared terms are $O(\eta^2)$, uniformly in $K$
when $K\eta\le1/8$.

For $\Delta>0$ the change is $O(\Delta)$, sufficient except at
$s\le A_0\eta$ on the right. There the excess vanishes at zero for
every $t$, since $Y_j(0)=M_j$. It is even in $\xi$ by the conjugation
symmetry of the two Gram forms. Its second $\xi$ derivative, also
after one $t$ derivative, is $O_{A_0}(\eta^{-2})$ by the formulas.
The perturbation is thus $O_{A_0}(\Delta s^2/\eta^2)$, absorbed by
$w_0$. This proves the lemma.
\end{proof}

\subsection{A uniformly comparable pair of states}

We prove \eqref{eq:defect} first for a faithful state. Purify it to
$\psi=\psi_0+\chi$ by splitting at $\Pi_t$, with $\|\chi\|^2=h$.
Use $\rho=\omega_{RS}$, $\sigma=I_R\otimes\omega_S$, and write a
subscript $Y$ to adjoin $Y=B,E$ to both marginals. Thus
$\sigma_Y=I_R\otimes\tr_R\rho_Y$ throughout. Let $d$ be the $RS$
marginal of $|\chi\rangle\langle\chi|$. It satisfies $d\preceq\rho$
since the two branches are orthogonal on $BE$. For a fixed large $C_0$
put
\begin{equation}\label{eq:enlarged}
 A=\rho_B+C_0 I_B\otimes d,\qquad
 B_0=I_R\otimes\tr_R A .
\end{equation}
These are comparable to $I_B\otimes\rho$ and $I_B\otimes\sigma$,
respectively. Indeed the physical receiver dominates a constant times
$I_B\otimes(\rho-d)$, whereas the receiver of the other branch is
bounded above by $2I_B\otimes d$. Use
$|\psi\rangle\langle\psi|\succeq
|\psi_0\rangle\langle\psi_0|/2-|\chi\rangle\langle\chi|$.
The upper bounds follow from the qubit extension inequality.

Put $r=\exp(-x)$ and, for any pair $D,F$, use
\[
 K=r L_F+R_D,\qquad
 \mathcal F_{D,F}(W)=2\Re\langle D,W\rangle-\|W\|_K^2.
\]
The maximum is attained at $K^{-1}D$. Integrating the maximum minus
$\tr D/(1+r)$ over $dx$ gives $D(D\Vert F)$ by the scalar resolvent
formula in the two eigenbases. We use $\mathcal F_Y$ for the original
marginal pairs. Write
\[
 W'=(rL_{B_0}+R_A)^{-1}A
   =I_B W_0+\sum_{j=1}^3 P_j U_j .
\]
In particular $W_0$ is the normalized receiver trace of $W'$.
For an environmental trial $\widetilde W$ with integrable differences,
\begin{equation}\label{eq:trial}
 b-e\le Ch+\int
 \bigl[\mathcal F_B(W')-\mathcal F_E(\widetilde W)\bigr]\,dx .
\end{equation}
To verify the error term interpolate the added positive operator in
\eqref{eq:enlarged} by a factor $v\in[0,1]$. If $D_v$ is the
relative entropy of that pair, the integrated loss from using $W'$
on the original pair is $D_0-D_1+D'_1$, by differentiating the
quadratic maximum. Subtract the same remainder for the memory pair
obtained by tracing out $B$. The derivative of the difference is
bounded by $Ch(1+|\log v|)$, because both extended matrices lie
between $cv$ and $C$ times the corresponding memory matrices tensored
with the identity. Apply operator monotonicity of the logarithm in the
derivative of $-S(\rho_B(v))+S(\tr_R\rho_B(v))$. On the memory itself,
the remainder is $O(h)$ since $d\preceq\rho$. In detail, for a positive
increment $D'\preceq C D_0$ the remainder for $\tr D_v\log D_v$ is at
most $\tr D'(\log D_1-\log D_0)\le C\tr D'$. This proves
\eqref{eq:trial}, including subnormalized pairs.

The same derivative bound shows that the relative entropy increment
over the memory for the enlarged pair is at most $b+Ch$.
Completing the square at its memory optimizer and using comparability,
as in \eqref{eq:edgeM}, gives
\begin{equation}\label{eq:N}
 N=\int\sum_j\bigl(\|U_j\sqrt\rho\|_2^2+
                 r\|\sqrt\sigma U_j\|_2^2\bigr)\,dx
 \le C(b+h).
\end{equation}

\subsection{The two contour shifts}

This part completes the proof of Theorem~\ref{thm:defect}. We include
the estimates because bounding each frequency in absolute value
before the change of contour loses the scale $h/\eta$.

Use \eqref{eq:norms} for $Z_j=U_j$ with memory weights $\rho,\sigma$,
and define
\[
 \mathcal D=\int_{\mathbb R}(w_R n_R^2+w_L n_L^2)\,d\xi,\qquad
 \mathcal T=\int_{|\xi|>L}(n_R^2+n_L^2)\,d\xi .
\]
Write $[X]_j$ for the Pauli coefficient of $X$ in slot $j$, including
the identity slot $0$, and let $\perp$ mean deletion of that slot.
For $0<\Re z<1$ the transform of the complete optimizer is
\[
 c(z)T(z),\qquad
 c(z)=\pi/\sin(\pi z),\qquad T(z)=B_0^{-z}A^z .
\]
This follows by integrating $a/(a+rb)$ in the two eigenbases.
Put $\mathcal U=cT_\perp$ and $T_0=[T]_0$. Thus
$\widehat U_j=[\mathcal U]_j$ for $j\ne0$. We use the bounds
\begin{align}
 \|\widehat U_j(\ii\xi)\|_\infty&\le C\exp(-\pi|\xi|),\nonumber\\
 \|\tr_R\widehat U_j(1/2+\ii\xi)
                      \widehat U_j(1/2+\ii\xi)^\dagger\|_\infty
                  &\le C\exp(-2\pi|\xi|).                 \label{eq:point}
\end{align}
On the first line subtract the memory unitary
$\sigma^{-\ii\xi}\rho^{\ii\xi}$ in the identity slot. Comparability
in \eqref{eq:enlarged} bounds both differences of logarithms by a
constant, so Duhamel's formula cancels the pole at zero.
On the second line $\tr_R TT^\dagger=I_{BS}$. Compression to
individual Pauli coefficients costs a constant by Cauchy--Schwarz.
In particular $\mathcal T\le C\exp(-c/\eta)$ independently of both
memory dimensions.

Take $\widetilde W=I_E W_0+Y$ in \eqref{eq:trial}, where
$\widehat Y=\sum_j Y_j(z)\otimes\widehat U_j(z)$ uses
Lemma~\ref{lem:longlift}. Terms involving $W_0$ alone cancel. We claim
\begin{equation}\label{eq:saving}
 b-e\le Ch-c\mathcal D+C\eta^2\mathcal T+
                   C\sqrt{h\mathcal D/\eta}.
\end{equation}
For clarity we give the estimates for the linear and quadratic parts
separately. All contour translations can first be made for fixed
faithful matrices. Their imaginary powers are unitary and throughout
a fixed strip the real powers have finite norms. The scalar kernels
below give exponential decay at the horizontal ends.

\paragraph{Linear terms.}
At $I W_0$ the residual due to local matrix entries $\alpha,\beta$
of the first and second states is
\[
 (I-W_0)\alpha-r\beta W_0 .
\]
It is paired with the corresponding entry of the traceless trial
using the Hilbert--Schmidt pairing. The two residual pairings agree
on $|\psi_0\rangle\langle\psi_0|$, by compression. On the cross
terms and $|\chi\rangle\langle\chi|$ each local entry can be written
\[
 \alpha=\sqrt\rho H+J\sqrt\rho,\qquad
 \beta=\sqrt\sigma H'+J'\sqrt\sigma .
\]
Here $\|H\|_2,\|J\|_2\le C\sqrt h$ on $RS$ and
$\|H'\|_2,\|J'\|_2\le C\sqrt h$ on $S$ before adjoining $I_R$.
Indeed flatten the purifying vectors with the memory as row index.
The matrix of the physical branch is $\sqrt\rho$ times a contraction.
The other branch has squared Hilbert--Schmidt norm $h$ and its
memory marginal is dominated by $\rho$. Use the same argument after
including $R$ among the discarded systems. Put the purely bad term in
the left factors. Then both right factors come from
$|\chi\rangle\langle\psi_0|$.

For the left factors let $D_l=(I-W_0)\sqrt\rho H-r\sqrt\sigma H'W_0$.
On the ordinary Fourier line,
\begin{equation}\label{eq:leftres}
 \big\|\widehat{r^{-1/2}\sigma^{-1/2}D_l}(\ii\xi)\big\|_2
      \le C\sqrt h\exp(-\pi|\xi|).
\end{equation}
For the first term use the transform $-c(z)T(z)$ of $I-W'$ at
$z=-1/2+\ii\xi$ before taking the normalized local trace.
The outside factors $\sigma^{-1/2} B_0^{1/2}$ and
$A^{-1/2}\sqrt\rho$ are bounded. The second term uses
$H'T(1/2+\ii\xi)$ and the partial trace identity in \eqref{eq:point}.
The estimates give a total cost at most
\[
 C\sqrt h\int\exp(-\pi|\xi|)n_L(\xi)\,d\xi
 \le C\sqrt{h\mathcal D/\eta},
\]
since $\int\exp(-2\pi|\xi|)/w_L\,d\xi\le C/\eta$.

For the right factors the receiver test can be replaced exactly by
$\sum_j M_j U_j$ in the pairing. In both terms the adjoint of the
local test acts against the physical bra. Thus $M_j V=P_j V$ applies
also when $R$ has been traced out. The surviving scalar multipliers
on taking the adjoint are $d(-z)$ with $d=u-1$ or $v$. In particular
$d(0)=0$. Write
\[
 U_j^\sharp(z)=\widehat U_j(-\bar z)^\dagger
              =c(-z)[T(z)^{-1}]_j .
\]
This is the adjoint of the original coefficient on the Fourier line.

For the $J$ term use
\begin{equation}\label{eq:shiftplus}
 U_j^\sharp(z)T_0(z)=[T(z)^{-1}\mathcal U(z)]_j ,
\end{equation}
which follows by expanding $T^{-1}T=I$.
Up to signs and fixed local factors the pairing becomes an integral of
$d(-z)c(z)\varphi(z)$ on $\Re z=0$, with
\[
 \varphi(z)=\tr\sqrt\rho\,[T(z)^{-1}\mathcal U(z)]_j J .
\]
We have
\begin{equation}\label{eq:phibounds}
 |\varphi(\ii\xi)|\le C\sqrt h\,n_R(\xi),\qquad
 |\varphi(1/2+\ii\xi)|\le C\sqrt h\,n_L(\xi).
\end{equation}
The first uses the left side of \eqref{eq:shiftplus} and contractivity
of $T_0(\ii\xi)$. For the second, in $T^{-1}=A^{-z}B_0^z$ use
$\|\sqrt\rho A^{-z}\|_\infty\le C$ and
$\|B_0^z\mathcal U(z)\|_2\le C n_L$ on this boundary.

Move to $\Re z=1/2$. The pole at zero is removable by $d(0)=0$.
The new integral is bounded as in \eqref{eq:leftres}. The two poles
$a$ of $d(-z)$ inside the strip satisfy $a\asymp\eta$ and have residues
$O(\eta)$, so it suffices to bound $\varphi(a)$. Use the kernel
\[
 K_a(z)=\exp(z^2-a^2)\frac za
           \left(\frac{2a}{z+a}\right)^3\frac1{z-a}.
\]
Its only pole inside the strip has residue one, and the zero at the
origin is essential here. On the two lines it satisfies
\[
 |K_a(\ii\xi)|\le
 \frac C a\frac{|\xi|/a}{(1+(\xi/a)^2)^2}\exp(-\xi^2),\qquad
 |K_a(1/2+\ii\xi)|\le Ca^2\exp(-\xi^2).
\]
The sum of the integrals of the squared bounds divided by $w_R,w_L$,
respectively, is $O(1/\eta)$ by rescaling $|\xi|\le1$ by $a$
and using the Gaussian decay outside. Cauchy's formula and
\eqref{eq:phibounds} therefore give
$|\varphi(a)|\le C\sqrt{h\mathcal D/\eta}$.

For the $J'$ term, cyclicity and the transform of $r W'$ give the
factor $c(1+z)\tr_R[T_0(1+z)U_j^\sharp(z)]$ paired against
$J'\sqrt{\omega_S}$ on $S$. Explicitly the pairing, up to its
multiplier and sign, is
\[
 c(1+z)\tr_S\!\left[\sqrt{\omega_S}\,
 \tr_R(T_0(1+z)U_j^\sharp(z))\,J'\right].
\]
The Hilbert--Schmidt norm of $J'$ is taken on $S$ alone.
The required identity is now
\begin{equation}\label{eq:shiftminus}
 \tr_R[T_0(1+z)U_j^\sharp(z)]
   =-\tr_R[\mathcal U(1+z)T(z)^{-1}]_j .
\end{equation}
Indeed $T(1+z)T(z)^{-1}=B_0^{-1-z}A B_0^z$ has partial trace
$I_{BS}$ over $R$, and $c(1+z)=c(-z)$. Move the contour to
$\Re z=-1/2$. There are no residues in this direction. Removability
at zero follows from the left side of \eqref{eq:shiftminus} and
$d(0)=0$. On the new line put $X=\sqrt\sigma\,\mathcal U(1+z)$,
$Y_0=T(z)^{-1}$. Then $\|X\|_2\le C n_L(\xi)$ and
$\tr_R Y_0^\dagger Y_0=I_{BS}$. Block Cauchy--Schwarz gives
\[
 \|\tr_R XY_0\|_2\le
 \|X\|_2\|\tr_R Y_0^\dagger Y_0\|_\infty^{1/2}.
\]
For example, pair the left side with a Hilbert--Schmidt unit test
on $BS$ and use cyclicity. This proves the same integral estimate
without paying a factor depending on $\dim R$.

For both initial Fourier pairings one can avoid distributional
boundary values. The difference test has transform vanishing at zero
and an integrable primitive vanishing at both ends, by extension to
a small open strip for fixed parameters. Integrate by parts. The
derivative of $W'$ has transform $z c(z)T(z)$, and
$rW'=B_0^{-1}(I-W')A$. These identities give exactly the two
integrands above after division by $z$.

\paragraph{Quadratic terms.}
Complete the physical part to a state of memory marginal $\rho$
by adding $V_t(|0\rangle\langle0|\otimes d)V_t^\dagger$ on the
site and memory. On this state \eqref{eq:excess} and
Lemma~\ref{lem:longlift} give $-c\mathcal D+C\eta^2\mathcal T$.
The two positive terms of mass $h$ in the difference from the true state
each have right-boundary cost $O(h\exp(-2\pi|\xi|))$ by
\eqref{eq:point}. On the left, trace out $R$ before applying the
second bound in \eqref{eq:point}, since the second argument carries
an unnormalized identity on $R$. This gives the same estimate. The
physical part on that line has cost at most $C n_L(\xi)^2$. The left cross terms cost at most
$C\sqrt h\int\exp(-\pi|\xi|)n_L(\xi)\,d\xi$ by Cauchy--Schwarz.
On the right move the contour once more. Up to complex conjugation
each cross term is an integral of
\[
 d_1(-z)d_2(z)\varphi(z),\qquad
 \varphi(z)=\tr\sqrt\rho\,U_i^\sharp(z)\widehat U_j(z)J ,
\]
where $d_1,d_2$ are bounded linear combinations of $1,u,v$.
The bounds \eqref{eq:phibounds} hold with an extra factor
$C\exp(-\pi|\xi|)$. For the first use \eqref{eq:point}, and for
the second use
$\|\sqrt\rho U_i^\sharp(z)\sigma^{-1/2}\|_\infty
 \le C\exp(-\pi|\xi|)$, by compressing $c(-z)A^{-z}B_0^z$ to one
Pauli coefficient and comparing the outside factors.
Both traceless coefficients are regular at zero. The shift to
$\Re z=1/2$ and the kernel $K_a$ give the same bound including the
residues. This establishes \eqref{eq:saving}.

Finally, Young's inequality gives, for a smaller $c>0$,
\begin{equation}\label{eq:retained}
 b-e\le Ch/\eta-c\mathcal D+C\eta^2\mathcal T .
\end{equation}
Use $\mathcal T\le C\exp(-c/\eta)$ from \eqref{eq:point}, or
$\mathcal T\le2\pi N\le C(b+h)$ from \eqref{eq:N}, absorbing the
term in $b$ in the latter case. This proves \eqref{eq:defect}.
Admixture of a faithful state followed by continuity proves the result
for every finite-dimensional state.
\hfill$\square$

\section{The cost of a common quantum memory}\label{sec:lower}

The exponential term in \eqref{eq:ssupper} has the correct scale.
We give a construction because applying a qualitative positivity
criterion to a metric violation does not control the resulting rate.

\begin{theorem}\label{thm:assisted}
For some $c,C,\Delta_0>0$, if $0<\Delta\le\Delta_0$ then
\[
 \exp(-C/\sqrt\Delta)\le Q_{\rm ss}(N_t)
       \le\exp(-c/\sqrt\Delta).
\]
The lower estimate holds for the coherent information of
one use of $N_t$ and a symmetric side channel of output dimension
$O(\Delta^{-1/2})$. In particular $Q_{\rm ss}(N_t)>0$ for every
$t>2/3$, by output degradation.
\end{theorem}

\subsection{A two-qubit input and an auxiliary register}

Start with the example of Iyer et al.\ \cite[Example 2]{Iyer}.
On the channel input and a retained qubit take
\[
 \zeta=\operatorname{diag}(3,1,1,3)/8,\qquad
 X=|00\rangle\langle11|+|11\rangle\langle00|.
\]
For $Y=B,E$ the notation $\zeta_Y,X_Y$ includes the retained qubit.
Let $g_Y(u)=J_Y(u)$ in the notation of Section~\ref{sec:blocks}
for this pair. At the center,
\begin{equation}\label{eq:seed}
 g_B(1/2)=\frac{16t^2}{2+t},\qquad
 g_E(1/2)=\frac{16}3-g_B(1/2).
\end{equation}
For the first formula the two relevant diagonal entries are
$(2+t)/8$. For the second, the dilation in Section~\ref{sec:strip}
gives $N_t^c(H)=W(H\otimes I_F)W$, with
$W=a I+b\Phi_2$, $a=\sqrt{(1-t)/2}$, $b=\sqrt{2p_0}-a$.
Put $r=b/(2a)$ and
$U=\left(\begin{smallmatrix}1+r&r\\r&1+r\end{smallmatrix}\right)$.
On $00,11$ the matrix of $W$ is $aU$, and it is $aI$ on $01,10$.
The two transitions and their adjoints give
\[
 g_E(1/2)=64a^2 (U e_1)^\dagger
       \bigl(U\operatorname{diag}(3,1)U+3I\bigr)^{-1}U e_1 .
\]
Substitution of $t=r(r+1)/(r^2+r+1)$ gives \eqref{eq:seed}.
Both bases are uniformly faithful near $t_{\rm c}$. By symmetry about
$1/2$ and bounded second derivatives,
\begin{equation}\label{eq:seedgap}
 g_B(u)-g_E(u)\ge c\Delta-C(u-1/2)^2,\qquad 0\le u\le1 .
\end{equation}

We concentrate the integral defining the entropy Hessian near $1/2$
with explicit control of the size of the input perturbation.
For a large odd integer $m$ choose $4m$ equally spaced points
including the endpoints of $[1/8,1/4]$ and add their negatives.
Order the $N=8m$ points increasingly as $z_j$,
put $\tau_j=(1+z_j)/(1-z_j)$ and $x=2u-1$. Define
\[
 F_m(u)=\frac{(1-x^2)^m}{\prod_j(1+z_j x)}
       \left(\frac{\sin(m\arcsin x)}{mx}\right)^2.
\]
The quotient is extended continuously. We have
\begin{align}
 \int_0^1 u^2 F_m(u)^2\,du&\asymp m^{-1},&
 \int_0^1(u-1/2)^2u^2 F_m(u)^2\,du&=O(m^{-3}),\label{eq:local}\\
 F_m(u)&=\sum_{j=1}^N\frac{c_j}{1+u(\tau_j-1)},&
 |c_j|&\le\exp(Cm).                                      \label{eq:residues}
\end{align}
Indeed the paired denominator is at least
$(1-x^2/16)^{4m}\ge(1-x^2)^m$. The sine quotient has modulus at most
$\min\{1,1/(m|x|)\}$ and is bounded below near $|x|\le c/m$,
where the first factor is also bounded below. This proves
\eqref{eq:local}, also with the weight $1/(\pi\sqrt{u(1-u)})$.
Indeed the densities are comparable for $|x|\le1/2$ and elsewhere
$F_m^2=O(m^{-4})$ against an integrable weight.
For odd $m$ the sine is a polynomial of degree $m$, so the numerator
has degree below $N$. At a pole $x=-1/z_j$ it is bounded by
$\exp(Cm)$ by binomial expansion. The absolute product of the other
linear factors there is at least
$(c/N)^{N-1}(j-1)!(N-j)!\ge\exp(-CN)$ by spacing. This proves
\eqref{eq:residues}.

Add coordinates $0,*$ to the $N$-dimensional register. Set
\[
 T=\operatorname{diag}(1,1,\tau_1,\ldots,\tau_N),\quad
 Z_0=\tr T,\quad v=N^{-1/2}\sum_{j=1}^N|j\rangle .
\]
Choose $w$ in the last $N$ coordinates with $v_jw_j=\alpha c_j$,
$\alpha=\exp(-C_0m)$, where $C_0$ is so large that $\|w\|\le1$.
With $H_{a,b}=|a\rangle\langle b|+|b\rangle\langle a|$ put
\begin{equation}\label{eq:aug}
 \zeta'=Z_0^{-1}(T\otimes\zeta+\epsilon H_{*,v}\otimes X),
 \qquad X'=Z_0^{-1}H_{w,0}\otimes\zeta .
\end{equation}
The register and the retained qubit form the memory $S$. For small
$\epsilon$, before normalization all input and output bases have
spectra in a fixed compact subinterval of $(0,\infty)$.

\subsection{Computing the gain}

Work before dividing by $Z_0$. When $\epsilon=0$, the optimizer
for $J_Y(u)$ of the enlarged pair has entries in blocks $j0$ and
$0j$ equal to the identity times
$w_j/(1+u(\tau_j-1))$ and $w_j/(1+(1-u)(\tau_j-1))$, respectively.
Its value is the same at the two outputs. Perturbing the base by
$\epsilon$ leaves its trial value unchanged and produces the residual
\begin{equation}\label{eq:poles}
 -\epsilon\alpha\bigl[u F_m(u)|*\rangle\langle0|
 +(1-u)F_m(1-u)|0\rangle\langle *|\bigr]\otimes X_Y .
\end{equation}
The gain is exactly the inverse quadratic form on the residual.
For the unperturbed inverse the two blocks are orthogonal and use
$g_Y(u)$. Using the perturbed inverse instead changes this gain by
relative $O(\epsilon)$ by the uniform spectral bounds.
Returning to normalized states and integrating gives a difference of
negative entropy Hessians at least
\begin{equation}\label{eq:gain}
 \frac{2\epsilon^2\alpha^2}{Z_0}
 \int_0^1 u^2 F_m(u)^2
 \bigl[c\Delta-C(u-1/2)^2-C\epsilon\bigr]\,du.
\end{equation}
The memory alone has the unperturbed value exactly, since
$\tr_A X=0$. In particular the environment Hessian minus the memory
Hessian is at most $C\epsilon^2\alpha^2/(Z_0m)$.

Take $m$ odd of order $A_0/\sqrt\Delta$ for large fixed $A_0$, and
$\epsilon=c_0'\Delta$ for small fixed $c_0'$. Use a fair binary
label $R$ and the conditional inputs $\zeta'\pm l X'$ with
$l=\exp(-C_2m)$. The binary Holevo information on each side is
$l^2/2$ times the corresponding Hessian, up to $O(l^3)$.
The constant is uniform: before normalization the bases have a
uniform spectral gap, the directions have bounded norm, and the
third entropy derivative is bounded by a constant times the dimension
by the resolvent formula for the logarithm. Division by $Z_0\asymp m$
removes this factor, and the logarithm of $Z_0$ contributes only an
affine term. Choose $C_2>2C_0$ sufficiently large. Then
$l^3=o(l^2\alpha^2m^{-8})$ in both constructions and the physical state
satisfies
\begin{equation}\label{eq:physicalgain}
 b-e\ge c\Delta M_m,\qquad e\le C M_m,\qquad
 M_m=\frac{l^2\epsilon^2\alpha^2}{Z_0m}\ge\exp(-Cm).
\end{equation}
The memory information cancels in the difference $b-e$.
Together with \eqref{eq:ss} and \eqref{eq:ssupper} this gives the rate.

To see the side dimension directly, purify the state on $RAS$ by
a register $S'$ of dimension $O(m)$. Embed $S,S'$ into orthogonal
summands of a common space and superpose the purification and its
swap with equal amplitudes. The side input lies in the symmetric
subspace of two copies of this space. Tracing out either copy gives
two orthogonally flagged branches. By purity, the sum of their coherent
informations is $I(R:BS)-I(R:ES)$. Thus the coherent information with
the symmetric channel is $(b-e)/2$, proving Theorem~\ref{thm:assisted}.

\subsection{Sharpness of the relative comparison with memory}

For every $n$ and small $\Delta>0$,
\begin{equation}\label{eq:relative-lower}
 \sup_{S,\rho,\sigma}\frac{D_{B^n S}}{D_{E^n S}}
 \ge \bigl(1+\exp(-C/\sqrt\Delta)\bigr)^n ,
\end{equation}
where the denominator is positive and finite.
Indeed, the quadratic form
\[
 G_D(X)=\tr X D^{-1/2}X D^{-1/2}
 =\int_0^1\frac{J_D(u)}{\pi\sqrt{u(1-u)}}\,du
\]
for Hermitian $X$ is multiplicative on tensor products. With this
weight \eqref{eq:gain} still holds and the environment metric is
bounded above by a constant. Thus the desired ratio holds first for
$G$ by tensoring the direction and the base. To return to the entropy
Hessian, append one more retained qubit with base
$\operatorname{diag}(\exp x,1)/(1+\exp x)$ tensored with the current
base, and direction $H_{0,1}$ tensored with the current direction.
Integrate its entropy Hessian against
$\exp(x/2)/(1+\exp x)\,dx$ on $\mathbb R$. The resulting form is a
fixed positive multiple of $G$, by substituting $y=\exp(x)a/b$ for
each eigenvalue pair $a,b$ in the divided difference of the logarithm.
Indeed, including both off-diagonal blocks gives the factor
\[
 \frac{2}{\sqrt{ab}}\int_0^\infty
 \frac{\log y}{\sqrt y\,(y-1)}\,dy=\frac{2\pi^2}{\sqrt{ab}},
\]
by splitting at one, inverting the upper half and summing the geometric
series on $(0,1)$. Thus some $x$ has at least the ratio for $G$. Infinitesimal state
perturbations give \eqref{eq:relative-lower}.

\section{Sharp local bounds with two constraints}\label{sec:sharp}

For $H,J\ge0$ let $F_\Delta(H,J)$ be the supremum of $b-e$ in
Section~\ref{sec:defect} subject to $h\le H$, $e\le J$, allowing
arbitrary finite $R,S$. Put
\[
 A(H,J)=H+\min\{H\log(\mathrm e/H),H^{2/3}J^{1/3}\},\qquad A(0,J)=0 .
\]
\begin{theorem}\label{thm:sharp}
For $0\le\Delta\le\Delta_0$, $0\le H\le H_0$, $0\le J\le2\log4$
with $\Delta_0,H_0>0$ sufficiently small, one has
\begin{align}
 F_\Delta(H,J)&\le C\bigl(A(H,J)+
        \Delta\min\{J,\exp(-c/\sqrt\Delta)\}\bigr),\nonumber\\
 F_\Delta(H,J)&\ge c\bigl(A(H,J)+
        \Delta\min\{J,\exp(-C/\sqrt\Delta)\}\bigr).
 \label{eq:sharp}
\end{align}
At $\Delta=0$ omit the terms multiplied by $\Delta$.
\end{theorem}

At the cloning point even the best local estimate with unrestricted
memory therefore has a logarithmic loss when the second constraint
is inactive. Theorem~\ref{thm:bridge} asks whether an entire block
on the bare channel can avoid this loss.

\begin{proof}
For the upper bound use \eqref{eq:defect}. For the logarithmic term
take $\eta=c'/\log(\mathrm e/H)$ with $c'$ small. For the other term
take $\eta=(H/J)^{1/3}$ capped at $\eta_0$. In either case increase
$\eta$ to $C_0\sqrt\Delta$ if required. This only decreases $H/\eta$,
and the second term after an increase has the asserted bound.
Zero constraints follow by taking limits.

For the lower bound classical mixing with a flag in $S$ takes convex
combinations of all three quantities $h,b,e$. Mixing a Bell state
on $RB$ with fixed environment, of weight $H$, with an uncorrelated
physical state proves the term of order $H$. Mixing the physical
example \eqref{eq:physicalgain} with an uncorrelated physical state
gives the last term of the lower bound. We prove the remaining term
by a perturbation perpendicular to the physical range.

\paragraph{The perturbation.}
Use \eqref{eq:aug} with $\epsilon=m^{-2}$, $l=\exp(-C_2m)$ for
sufficiently large $C_2$, and assume $\Delta m^2\le1$.
Let $\psi$ be a purification of the resulting physical binary
ensemble, with a second copy of the label held by the purifier. Put
\[
 a_m=\frac{l\epsilon\alpha}{\sqrt{Z_0}\,m}.
\]
Equations \eqref{eq:local} and \eqref{eq:gain}, including the memory
subtraction, imply
\begin{equation}\label{eq:basecost}
 (b-e)(\psi)\ge-Ca_m^2/m,\qquad e(\psi)\le C m a_m^2 .
\end{equation}
Write $L_Y$ in the label blocks as
$\log(\zeta'_Y\pm l X'_Y)-\log\zeta'_Y$ for $Y=B,E$, extended by
identities. We claim
\begin{equation}\label{eq:normal}
 \|(I-\Pi_t)(L_B-L_E)\psi\|\ge c a_m .
\end{equation}

First replace the logarithm difference by
$\pm l D\log_{\zeta'_Y}(X'_Y)$ with operator norm error $O(l^2)$,
using the uniform bounds before division by $Z_0$.
This derivative is the integral of the resolvent optimizer in $u$.
The unperturbed term is common to both outputs. For the correction
use \eqref{eq:poles}, replacing the inverse by its unperturbed value
at a Hilbert--Schmidt cost $O(\epsilon^2\alpha/m)$ after integration
and before multiplication by $l$. Indeed $F_m\ge0$,
$\int F_m\asymp1/m$ and
$\int|u-1/2|F_m(u)\,du=O(\log(m)/m^2)$ by the same bounds as in
\eqref{eq:local}. The inverse on the two residual blocks is uniformly
Lipschitz in $u,t$. Thus the correction to the derivative is
\[
 -\epsilon\alpha\left(\int_0^1uF_m(u)\,du\right)
 H_{*,0}\otimes H_Y+o_{\|\cdot\|_2}(\epsilon\alpha/m),
 \qquad
 H_Y=\left.(\tfrac12 L_{\zeta_Y}+\tfrac12 R_{\zeta_Y})^{-1}X_Y
          \right|_{t=t_{\rm c}} .
\]
At the cloning point $H_B=2X$ and $H_E=H_C\otimes I_F$ with $H_C$
the copy of $H_B$ on $C$ and the retained qubit. The latter equality
also follows by completing the square at the $C$ optimizer, since
$g_E(1/2)=g_C(1/2)$ and $\zeta_E$ is faithful.
The vector map $(H_B-H_C)V_{t_{\rm c}}$ is nonzero and antisymmetric
on $BC$. On $|0\rangle_A|0\rangle_{\rm ret}$ the $F=0$ component
of the image is
$2\sqrt{2/3}(|10\rangle-|01\rangle)_{BC}|1\rangle_{\rm ret}$.
Its component perpendicular to the range has norm bounded
below for all small $\Delta$. Both input states are between $cI/Z_0$
and $CI/Z_0$. Thus applying the main term to the purification gives
the lower bound in \eqref{eq:normal}, whereas the Hilbert--Schmidt
error costs $o(a_m)$ and $l^2=o(a_m)$.

Let $\zeta_\perp$ be the normalized vector on the left of
\eqref{eq:normal} and take $\psi_x=\cos x\,\psi+\sin x\,\zeta_\perp$.
Then $h=\sin^2 x$. The derivative of $b-e$ at zero is twice the norm
in \eqref{eq:normal}, by differentiation of the entropies. The label
terms cancel. For $|x|\le c/\sqrt{Z_0}$ all marginal states involved
in $b,e$ have spectra between $c'/Z_0$ and $C'/Z_0$. This follows
by writing each purification as a matrix, whose initial operator norm
is $O(1/\sqrt{Z_0})$ and whose perturbation has Hilbert--Schmidt
norm at most $2|x|$. Their first derivatives have Hilbert--Schmidt
norm $O(1/\sqrt{Z_0})$ and second derivatives have trace norm $O(1)$.
The derivative of the logarithm has norm $O(Z_0)$ on Hilbert--Schmidt
space and its scalar part in the entropy derivative can be subtracted.
Both second derivatives $b'',e''$ are therefore bounded. In particular
\[
 (b-e)(\psi_x)\ge-Ca_m^2/m+2cxa_m-C'x^2\qquad (0\le x\le c_*/\sqrt{Z_0}).
\]
Both steps below lie in this interval for all sufficiently large $m$.
Since $e\ge0$, testing in the direction of decreasing $e$ with step
$\sqrt m\,a_m$ also gives $|e'(0)|\le C\sqrt m\,a_m$ by
\eqref{eq:basecost}. Taking $x=A_1 a_m/m$ for a large fixed $A_1$
gives examples with
\begin{equation}\label{eq:transverse}
 h_m\asymp a_m^2/m^2\ge\exp(-C_1m),\qquad
 b-e\ge c m h_m,\qquad e\le C m^3 h_m .
\end{equation}

\paragraph{Selecting the order.}
For $H>0$ put $r=\min\{\log(\mathrm e/H),(J/H)^{1/3}\}$.
Bounded $r$ is covered by the linear term. Otherwise take odd
$m$ between $a r$ and $2ar$ for a sufficiently small fixed $a>0$.
If $\Delta m^2\le1$, then $h_m\ge H$ and $Cm^3H\le J$.
Use the example with probability $H/h_m$ in a flagged mixture.
If $\Delta m^2>1$, then $r>1/(2a\sqrt\Delta)$.
Both $\Delta J$ and $\Delta\exp(-C/\sqrt\Delta)$ are at least a
constant times $rH$. Indeed $J\ge r^3H$, $H\le\exp(1-r)$ and $a$
can be chosen after the exponent constant in \eqref{eq:physicalgain}.
The physical example already suffices in this case. Taking the maximum
of the three lower bounds proves \eqref{eq:sharp}.
\end{proof}

\section{Charging only correlations lost to the environment}
\label{sec:correlation}

The factor $n$ in \eqref{eq:allstate} can be replaced by an intrinsic
quantity that vanishes on every state separable across sites. This
gives a necessary condition on low-energy states in the threshold
criterion of Theorem~\ref{thm:bridge}. For sites $A_i=B_i E_i$ put
\[
 T(A^n|Z)=\sum_i S(A_i|Z)-S(A^n|Z),\qquad
 L_{\rm q}(\omega)=\inf_Z\{T(A^n|Z)-T(B^n|Z)\}.
\]
The infimum is over all finite quantum extensions of the given state.
The difference is nonnegative by the chain rule and strong subadditivity.

\begin{theorem}\label{thm:correlation}
Under the assumptions of Theorem~\ref{thm:defect},
\begin{equation}\label{eq:correlation}
 S(B^n)-S(E^n)\le
 Ch/\eta+C\eta^2\exp(-c/\eta)L_{\rm q}(\omega).
\end{equation}
In particular at $t=t_{\rm c}$ a sequence of logical states with
$k=\log d$ and $h=o(k)$ must have
$L_{\rm q}\ge k\exp(c k/h)$ eventually.
\end{theorem}

For a separable state take the classical label of a decomposition
into product states. More generally, if
$E_{\rm sq}(A^n)=\tfrac12\inf_Z T(A^n|Z)$ denotes the version of
multipartite squashed entanglement based on total correlation
\cite{Squashed}, then
\[
 L_{\rm q}\le2\bigl(E_{\rm sq}(A^n)-E_{\rm sq}(B^n)\bigr).
\]
Use an extension near the infimum for $A^n$ and the lower bound
$2E_{\rm sq}(B^n)$ for the second term. Thus it is the \emph{loss}
of this quantity that can be used in \eqref{eq:correlation}.

\subsection{Reduction to a common marginal}

Fix an extension $Z$ and purify further by a system $T$. At site $i$
write $S=B_{<i}E_{>i}$ and suppress the index on $B,E$.
For $R=Z,T$ use
$J_R=I(R:B|S)-I(R:E|S)$. Set $a=I(E:S|BZ)$.
We will prove
\begin{equation}\label{eq:jointedge}
 J_Z+J_T\le Ch_i/\eta+C\eta^2\exp(-c/\eta)a .
\end{equation}
The sum of the left sides is twice $S(B^n)-S(E^n)$ by \emph{global}
purity. The sum of the $a$'s is at most $T(A^n|Z)-T(B^n|Z)$:
discard $E_1,\ldots,E_n$ in order. At step $i$ the exact drop is
$I(E_i:B_{<i}A_{>i}|B_iZ)$, which dominates $a$.
Taking the infimum gives \eqref{eq:correlation}. Its logical consequence
uses $\eta=2Ch/k$ and \eqref{eq:swap}.

Apply \eqref{eq:retained} separately with the two references and denote
the respective integrals by $\mathcal D_R,\mathcal T_R$. For this
section let $D_R$ denote the enlarged first matrix in
\eqref{eq:enlarged}, with $A=\tr_R D_R$. The key observation is that
$A$ is the same for both choices of $R$: tracing out $R$ commutes
with the enlargement. Define, suppressing identity factors,
\[
 \alpha_z^R(P)=D_R^z P D_R^{-z},\qquad
 \beta_z(P)=A^z P A^{-z},\qquad
 d_\theta^R(v)^2=\sum_P
 \|(\alpha_{\theta+\ii v}^R(P)-\beta_{\theta+\ii v}(P))\sqrt{D_R}\|_2^2 ,
\]
where $P$ runs over the three nonidentity Paulis on $B$ and
$\theta=0,1/2$. Use faithful states first. For either reference,
the norms of Section~\ref{sec:defect} satisfy
\begin{equation}\label{eq:dweights}
 n_R(v)^2\asymp |c(\ii v)|^2 d_0^R(v)^2,\qquad
 n_L(v)^2\asymp |c(1/2+\ii v)|^2 d_{1/2}^R(v)^2 .
\end{equation}
In these two norms the subscripts still refer to the two lines.
Indeed for $T(z)=A^{-z}D_R^z$ one has
$[P,T(z)]=A^{-z}(\beta_z(P)-\alpha_z^R(P))D_R^z$.
Use the flat weight comparison in \eqref{eq:enlarged}, multiplying
on the right by $\sqrt{D_R}$ on the first line and on the left by
$\sqrt A$ on the second. The sum of squared Pauli commutators for
a flat weight is a constant times the squared norm of the traceless
part, by the Pauli expansion. Thus for each fixed $M$
\begin{equation}\label{eq:boundedfreq}
 \int_{-M}^M \bigl(d_0^R(v)^2+d_{1/2}^R(v)^2\bigr)\,dv
      \le C_M\eta^{-2}\mathcal D_R .
\end{equation}
The pole of $c(\ii v)$ compensates exactly for the zero of $w_R$ at
the origin.

\subsection{A second representation of the observables}

For the reference $Z$ we claim there are Hermitian contractions
$\gamma_v(P)$ on $BZ$ such that
\begin{equation}\label{eq:mirror}
 \int_{-M}^M\sum_P
 \|(\alpha_{\ii v}^Z(P)-\gamma_v(P))\sqrt{D_Z}\|_2^2\,dv
 \le C_M(a+h_i).
\end{equation}
Write $\rho$ for the original $BESZ$ state and put
\[
 U_v=\rho_{BZ}^{\ii v}\rho_{BSZ}^{-\ii v},\qquad
 V_v=\rho_{BEZ}^{\ii v}\rho_{BESZ}^{-\ii v}.
\]
Relative entropy data processing gives the quantitative estimate
\begin{equation}\label{eq:relativeunits}
 \int_{-M}^M\|(U_v-V_v)\sqrt\rho\|_2^2\,dv\le C_M a .
\end{equation}
Here are details. Write $a$ as the relative entropy drop for
$(\rho,I_E\otimes\rho_{BSZ})$ under discarding $S$. In the variational
integral of Section~\ref{sec:defect}, the optimum for the smaller pair,
extended by identity, has the same trial value on the larger pair.
Completing the square and keeping just the right multiplication cost
bounds the squared $L^2(dx)$ norm of the difference of optimizers
weighted on the right by $\sqrt\rho$. Its transform is $c(\ii v)$
times the difference of
$\rho_{BSZ}^{-\ii v}\rho_{BESZ}^{\ii v}$ and
$\rho_{BZ}^{-\ii v}\rho_{BEZ}^{\ii v}$, with that weight.
Common constant terms cancel. Plancherel on the fixed interval and
unitary multiplication on the left by $\rho_{BZ}^{\ii v}$ and on
the right by $\rho_{BESZ}^{-\ii v}$ prove \eqref{eq:relativeunits}.

The $BEZ$ marginal of $V_v\rho V_v^\dagger$ is unchanged. Hence
$\|(I-\Pi_t)V_v\sqrt\rho\|_2^2=h_i$. It follows that
\[
 \int_{-M}^M\|(I-\Pi_t)U_v\Pi_t\sqrt\rho\|_2^2\,dv\le C_M(a+h_i).
\]
The matrix $[V_t^\dagger P_j(I-\Pi_t)P_k V_t]_{j,k=1}^3$
is $(1-t)(I+t H)$ with $H=[P_jP_k]$, by the calculation of
Lemma~\ref{lem:cp}. Its uniform positive lower bound controls the
squared norms of the three traceless coefficients of $U_v$ on the
physical branch. It consequently controls all
$\|[P,U_v]\Pi_t\sqrt\rho\|_2^2$ up to a fixed factor.
Removing $\Pi_t$ costs $O_M(h_i)$ in the integral.

One may now replace the two receiver marginals defining $U_v$ by
$D_{BZ}=\tr_S D_Z$ and $D_Z$, and the weight by $\sqrt{D_Z}$.
For precision, write $\widetilde U_v=D_{BZ}^{\ii v}D_Z^{-\ii v}$.
The weighted commutator with $U_v$ changes in squared norm by
$O(h_i)$ on enlarging the weight, since the added matrix is positive
of trace $O(h_i)$. Also
$\|(\widetilde U_v-U_v)\sqrt{D_Z}\|_2^2\le C_M h_i$.
To see this, replace the left factor first in $\widetilde U_v$ and
use the invariance of $D_Z$ under its own imaginary powers, then
replace the right factor. For either replacement use
\[
 |(x^{\ii v}-y^{\ii v})\sqrt x|\le C_M|\sqrt x-\sqrt y|,
 \qquad |v|\le M ,
\]
sum in the two eigenbases, and use
$\|\sqrt D-\sqrt F\|_2^2\le\tr(D-F)$ for $D\succeq F\succeq0$
by operator monotonicity of the square root. Right multiplication by
$P$ costs a constant since $P D_Z P\preceq C D_Z$. Multiplying the
commutator on the left by $D_{BZ}^{-\ii v}$ and on the right by
$D_Z^{\ii v}$ gives \eqref{eq:mirror}, after changing $v$ to $-v$,
with $\gamma_v(P)=D_{BZ}^{\ii v}P D_{BZ}^{-\ii v}$.

\subsection{Propagation from a bounded interval}

Fix a large absolute $a_0$, put $M=2a_0+2$, and write
\[
 m_0=C_M\bigl(\eta^{-2}(\mathcal D_Z+\mathcal D_T)+a+h_i\bigr).
\]
By \eqref{eq:boundedfreq} and \eqref{eq:mirror} there is a common
$s\in[a_0,2a_0]$ at which the three integrated squared discrepancies
are together at most $m_0$. Expand
$\beta_{\ii s}(P)=\sum_{j=0}^3 G_j P_j$. The $G_j$ are Hermitian
contractions on $S$ and depend on $s,P$. Since $\gamma_s(P)$ acts
on $BZ$, comparability with the flat weight on the qubit supplies
for each $G_j$ a Hermitian operator on $Z$ with squared difference
at most $C m_0$ in the $D_Z$ weight. In particular
\begin{equation}\label{eq:commA}
 \|[G_j,\sqrt A]\|_2^2\le C m_0 .
\end{equation}
Indeed, if a Hermitian $G$ on a system with marginal $A$ has an
operator $H$ on the other side of a purification, then
$\|[G,\sqrt A]\|_2^2\le2\|(G-H)\psi\|^2$ for Hermitian $H$.
Minimizing in the Schmidt basis on a pair of indices of weights
$x,y$ gives the cost $(x-y)^2|G_{ij}|^2/(x+y)$, at least
$(\sqrt x-\sqrt y)^2|G_{ij}|^2$. Equation \eqref{eq:commA} now
concerns only the common marginal.

For either $R=Z,T$ we next show
\begin{equation}\label{eq:commD}
 \|[G_j,\sqrt{D_R}]\|_2^2\le C m_0 .
\end{equation}
Suppress $R$ temporarily. The coefficient $G_j$ times the qubit
identity is the Pauli conjugation average of $P_j\beta_{\ii s}(P)$.
For $|u|\le1$, expanding this average and replacing factors gives
\[
 \|(\alpha_{\ii u}(G_j)-\beta_{\ii u}(G_j))\sqrt D\|_2
 \le C\{d_0(s)+d_0(u)+d_0(u+s)\}.
\]
More explicitly first replace $\beta_{\ii s}(P)$ by $\alpha_{\ii s}(P)$
inside $\alpha_{\ii u}$. The new factor becomes
$\alpha_{\ii(u+s)}(P)$. Replace the remaining $\alpha$ factors from
left to right. Every factor still on the right is a Pauli conjugated
by imaginary powers of $D$, so maps $D$ to a matrix bounded above by
$CD$ by flat comparability. All factors on the left are contractions.
This proves the estimate with a fixed number of terms.
Use \eqref{eq:commA} also for the change from $\beta_{\ii u}(G_j)$
to $G_j$ in the $D$ weight by tracing out $R$. Integration and
\eqref{eq:boundedfreq} bound
$\int_{-1}^1\|(\alpha_{\ii u}(G_j)-G_j)\sqrt D\|_2^2du$ by $C m_0$.
Pairing the two spectral indices by Hermiticity and using
$\int_{-1}^1|\exp(\ii u x)-1|^2du\asymp\min(1,x^2)$ proves
\eqref{eq:commD}. Conversely the same scalar calculation gives for
$z=\ii v,1/2+\ii v$
\[
 \|(\alpha_z(G_j)-G_j)\sqrt D\|_2+
 \|(\beta_z(G_j)-G_j)\sqrt D\|_2\le C(1+|v|)\sqrt{m_0}.
\]

It follows that for $\theta=0,1/2$,
\begin{equation}\label{eq:propagate}
 d_\theta(v+s)\le C_1 d_\theta(v)+C_2(1+|v|)\sqrt{m_0}
\end{equation}
with $C_1$ independent of $a_0$. Indeed first replace
$\alpha_{\ii s}(P)$ by $\beta_{\ii s}(P)$ inside $\alpha_z$.
The difference is Hermitian, and $\|\alpha_z(H)\sqrt D\|_2
=\|H\sqrt D\|_2$ on both boundaries for Hermitian $H$. For each
remaining product use
\begin{align*}
 \alpha_z(G_jP_j)-\beta_z(G_jP_j)
  ={}&(\alpha_z(G_j)-G_j)\alpha_z(P_j)\\
     &+G_j(\alpha_z(P_j)-\beta_z(P_j))
       +(G_j-\beta_z(G_j))\beta_z(P_j).
\end{align*}
The first term uses $\alpha_z(P_j)D\alpha_z(P_j)^\dagger\preceq CD$
with equality for $\Re z=1/2$. In the last term trace down to $A$
and use the same fact for $\beta$.

Choose $a_0$ large enough that $2\log(2C_1+2)/a_0<2\pi$.
Iterate \eqref{eq:propagate} in squared integral over consecutive
intervals of length $s$ starting with $[0,s]$. Their bounds are
$C_{a_0}(2C_1+2)^{2j}m_0$ on the $j$th interval, by summing the
linear forcing term. Choose a negative step separately on the negative
half-line. The exponential decay in \eqref{eq:dweights} now gives
\[
 \mathcal T_Z+\mathcal T_T\le C\exp(-c L)m_0 .
\]
Substitute into the two copies of \eqref{eq:retained}, absorb the
terms with $\mathcal D_Z+\mathcal D_T$, and recall $L=1/(K\eta)$.
This proves \eqref{eq:jointedge}. For singular states regularize the
joint local state with the same faithful admixture for the two
marginals. The local argument needs only the common marginal.
We use purity only after taking the limit and summing over the path.
This proves Theorem~\ref{thm:correlation}.\qed

\section{A power law for stabilizer codes}\label{sec:stabilizer}

For stabilizer encoders we can remove the length from the fidelity
bound altogether. We can also decrease the error probability
below the cloning value under a local restriction on the stabilizer.
No restriction on the decoder is needed.

Use the binary symplectic Pauli alphabet $G=\mathbb F_2^2$, ignoring
phases. A stabilizer $S\subseteq G^n$ is an isotropic subspace of
dimension $n-k$. Its code space has dimension $d=2^k$. The encoder
in the next theorem is any isometry onto that space. Write $w_i$ for the
minimum weight of a stabilizer word nonzero at position $i$, with
$w_i=\infty$ if there is none.

\begin{theorem}\label{thm:stab}
There are absolute $s,c,C,\Delta_0>0$ such that at $t=t_{\rm c}$
every stabilizer code satisfies
\begin{equation}\label{eq:stab}
 F_e\le d^{-s/(1+s)} .
\end{equation}
For $0\le\Delta\le\Delta_0$ put
$\rho_i=(\Delta-c\exp(-Cw_i))_+$ and $L=\sum_i\rho_i^2$.
Then
\begin{equation}\label{eq:stabpart}
 F_e^{1+s}\le d^{-s}\exp(Cs L).
\end{equation}
In particular \eqref{eq:stab} holds on $0\le\Delta\le c\exp(-Cw)$
when every position is covered by a check of weight at most $w$.
For $d\ge2$ every trace-nonincreasing decoding branch with success
probability $p$ and joint probability $e$ of success and Bell error
on $\Phi_d$ satisfies
\begin{equation}\label{eq:stabherald}
 (p-e)^{1+s}\le 2(d-1)^{-s}\exp(Cs L)\,e^s .
\end{equation}
\end{theorem}

Thus bounded check weight on a covering family suffices. There
is no bound on the number of checks containing a given position.
More generally, if $m_w$ positions have $w_i>w$, then
$L\le\Delta^2m_w$ in the stated interval. Thus even when $k/n\to0$,
a power law survives if $\Delta^2m_w=o(k)$.
The proof uses an inverse power moment of a classical experiment.
The order of taking the reciprocal and averaging over experiments
is important.

\subsection{A one-letter comparison}

Write $W_t$ for addition of a Pauli error of law
$\pi_t=((1+3t)/4,(1-t)/4,(1-t)/4,(1-t)/4)$ on $G$.
Thus $W_t p=t p+(1-t)\mathbf1/4$ for a probability vector $p$.
A random subspace $F\subseteq G$ is zero or full with probability
$3/8$ each, and is each of the three lines with probability $1/12$.
The deterministic experiment $D_F$ reveals all symplectic linear
functions with labels in $F$, so its kernel is $F^\perp$.
Write $D$ for the experiment that records $F$ and its answer.
The law is unchanged by $F\mapsto F^\perp$.

For a classical channel $T$ put
\[
 I_T(p,v)=\sum_y\frac{(Tv)_y^2}{(Tp)_y},\quad
 A_T(P,Q)=\sum_y(TP)_y^{1+s}(TQ)_y^{-s},\quad R_T(P,Q)=1/A_T(P,Q).
\]
Here $\sum_i v_i=0$. Terms with a zero numerator vanish, and the
reciprocal of infinity is zero. Put $W=W_{2/3}$. Direct expansion gives
\begin{align}
 G_0(p,v)&:=I_D(p,v)-I_W(p,v)\nonumber\\
 &=\sum_i\frac{(8p_i-3)^2 v_i^2}{24p_i(1+8p_i)}
  +\frac1{12}\sum_{\{ij|kl\}}
    \left(\frac1{r(1-r)}-4\right)(v_i+v_j)^2,\qquad r=p_i+p_j .
 \label{eq:classgap}
\end{align}
Sum over the three unordered partitions into pairs. This uses
$\sum_{\{ij|kl\}}(v_i+v_j)^2=\sum_i v_i^2$.
For nonzero $v$ equality requires, up to permutation and scaling,
\begin{equation}\label{eq:contact}
 p=(3,3,1,1)/8,\qquad v=(1,-1,0,0).
\end{equation}
Indeed exactly two coordinates can be active, and the other two
probabilities are then fixed by the second sum. The same reasoning
on the support excludes boundary equality.

\begin{lemma}\label{lem:harmonic}
Let $M$ be a fixed classical experiment on the four symbols with
finite output and strictly positive transition probabilities. Suppose
$I_D-I_M\ge c G_0$ for all priors and tangents. Then, for all
sufficiently small fixed $s>0$ and all $P,Q$,
\begin{equation}\label{eq:harmonic}
 R_M(P,Q)\ge\mathbb E_F R_{D_F}(P,Q).
\end{equation}
For a single position the left side exceeds the right by at least
$c's\|P-Q\|_2^4$. The non-strict comparison remains valid with
arbitrary common classical observations provided the experiment uses
fresh randomness conditional on its input. It tensorizes over positions.
\end{lemma}
\begin{proof}
For $0<s<1$, $v=P-Q$ and $p_\lambda=Q+\lambda v$ one has
\begin{equation}\label{eq:integrate}
 A_T-1=\frac{\sin(\pi s)}{\pi}
 \int_0^1\lambda^{-s}(1-\lambda)^{1+s} I_T(p_\lambda,v)\,d\lambda .
\end{equation}
For a scalar likelihood ratio $x$ this is the integral for
$x^{1+s}-1-(1+s)(x-1)$ with integrand
$(x-1)^2/(1+\lambda(x-1))$ times the stated weight. Multiply the standard
integral for $x^s$ by $x$, subtract the affine part at one and
substitute $\lambda=1/(1+u)$ in the integration variable $u$. The weight has mass $c_s=s(1+s)/2$ and normalized
law $\operatorname{Beta}(1-s,2+s)$.

First take $P\ll Q$. Let $a=\mathbb E_F(A_{D_F}-1)$, $b=A_M-1$.
The variance of the beta law is bounded below for $0<s\le1/3$.
Since $p_{\lambda,i}$ has slope $v_i$, the first sum of
\eqref{eq:classgap} yields
\[
 a-b\ge c s\sum_i v_i^4\ge c' s\|v\|_2^4 .
\]
Strict positivity of $M$ gives $b\le Cs\|v\|_2^2$, hence
$b^2\le Cs(a-b)$. Full revelation maximizes $A_{D_F}$ by convexity
and has probability $3/8$. Thus $U=\max_F(A_{D_F}-1)\le8a/3$.
For $s$ small enough,
$bU\le(8/3)(b^2+b(a-b))\le(a-b)/2$. Since
$\mathbb E_F(1-R_{D_F})\ge a/(1+U)$ and $1-R_M\le b$, if $a\le1$
we have
\[
 R_M-\mathbb E_F R_{D_F}\ge \frac{a-b-bU}{1+U}
                       \ge c's\|P-Q\|_2^4 .
\]
For $a>1$ use $a/(1+U)\ge3/11$ and $b=O(s)$. If $P\not\ll Q$,
full revelation has reciprocal zero whereas $R_M\ge(1+Cs)^{-1}$.
These cases also give the required margin for sufficiently small $s$.

With an additional observation $Y$ the joint reciprocal is
$\mathcal H((R_y)_y)$ for the conditional reciprocals, where
$c_y=P_Y(y)^{1+s}Q_Y(y)^{-s}$ and
\[
 \mathcal H(x)=\left(\sum_y c_y/x_y\right)^{-1}
   =\inf_{\sum_y\sqrt{c_y}u_y=1}\sum_y x_y u_y^2 .
\]
Omit zero weights. If the first marginal is not dominated by the
second, both joint reciprocals vanish. Otherwise this formula gives
monotonicity and concavity, also at zero by continuity. Apply the
one-letter comparison conditionally, then Jensen with the same
flag for all $y$. Taking the other observations to be the outputs
on all remaining sites gives the tensor assertion, with arbitrary
correlations in both input laws.
\end{proof}

\subsection{The terminal calculation}

First take $M=W$ in Lemma~\ref{lem:harmonic}. Write
$\mathcal L=S^\perp/S$ for the logical Pauli space, $|\mathcal L|=d^2$. Let $\mu(y,l)$
be the law of the syndrome and logical error of the physical noise,
using fixed representatives for the syndromes. For $P=U_S$ and
$Q=U_{S^\perp}$, uniform distributions on the indicated subspaces,
\begin{equation}\label{eq:syndromemoment}
 A_{W_t^{\otimes n}}(P,Q)=d^{2s}
 \sum_y\mu_Y(y)\sum_l\mu(l|y)^{1+s}.
\end{equation}
Indeed convolution with $P$ averages within a stabilizer coset and
convolution with $Q$ further averages all logical labels at fixed
syndrome. For a deterministic product of flags, write $F$ for the
direct sum of their spaces and put
\[
 H_F=\big((S^\perp\cap F^\perp)+S\big)/S\subseteq \mathcal L.
\]
The reciprocal for these two uniform laws is $(|H_F|/d^2)^s$, by
counting the images. Moreover $H_{F^\perp}=H_F^\perp$ in $\mathcal L$ by
orthogonality of intersection and sum. Since
$|H_F|\,|H_{F^\perp}|=d^2$, averaging the two patterns gives
\[
 \mathbb E_F R_{D_F}(P,Q)\ge d^{-s}.
\]
At the cloning point the same lower bound holds for the noisy
reciprocal by Lemma~\ref{lem:harmonic}.

The best Bell overlap equals $\mathbb E_y\max_l\mu(l|y)$.
Indeed the syndrome sectors are orthogonal, and on any sector the
Bell probabilities of a fixed recovery summed over the $d^2$ logical
Paulis equal one by the Hilbert--Schmidt orthogonality of that basis
and trace preservation. Correcting a most likely error attains the
bound. A fixed unitary change of the logical basis can be absorbed into
the decoder by cyclicity of the trace. Jensen and
\eqref{eq:syndromemoment} now prove \eqref{eq:stab} at the cloning point.

For the heralded bound take
\[
 P=U_S,\qquad Q=\frac{1}{d^2-1}\sum_{g\in\mathcal L\setminus\{0\}}U_{S+g},
\]
where a representative is chosen for each logical label.
For a deterministic pattern the cosets indexed by $H_F$ have the
same image law as $P$. All other images are disjoint from its support.
Thus
\begin{equation}\label{eq:shiftmoment}
 R_{D_F}(P,Q)=\left(\frac{|H_F|-1}{d^2-1}\right)^s,\qquad
 \mathbb E_F R_{D_F}(P,Q)\ge \tfrac12(d+1)^{-s}.
\end{equation}
For the inequality at least one of the two complementary hidden
spaces has size at least $d$.

Let $a(y,l)$ be the joint probability of success and a correct Bell
outcome conditional on the syndrome and logical error. Under the noisy
output laws for $P,Q$, its expectations are respectively $p-e$ and
$e/(d^2-1)$. Indeed each logical translation can be moved to the
reference by transposition. The $d^2-1$ nonidentity translations of
the Bell vector form an orthonormal basis for its orthogonal complement,
also after any fixed change of logical basis. In fact for logical
Paulis conjugated by a common unitary one still has
$L_l L_g\propto L_{l+g}$ and $\tr L_l^\dagger L_g=d\ind_{\{l=g\}}$.
Thus $\sum_{g\ne0}a(y,l+g)=p_{yl}-a(y,l)$, where $p_{yl}$ denotes
the success probability conditional on $(y,l)$. H\"older's inequality
and $0\le a\le1$ give
\[
 (p-e)^{1+s}\le A_{W_t^{\otimes n}}(P,Q)
                    \bigl(e/(d^2-1)\bigr)^s .
\]
At $t=t_{\rm c}$ the claim now follows from \eqref{eq:shiftmoment}
and Lemma~\ref{lem:harmonic}. We next show how to move below the
cloning error probability.

\subsection{A strictly positive intermediate experiment}
\label{sec:positiveexperiment}

We construct a fixed finite experiment $M$ satisfying the hypothesis
of Lemma~\ref{lem:harmonic} from which we build a comparison on an entire
block of correlated positions. Strict positivity is needed for the reciprocal
comparison. A deterministic revelation in the intermediate experiment
would give infinite moments on some of the pairs used above.

\begin{lemma}\label{lem:middle}
There is a permutation-symmetric finite experiment $M$ with all
transition probabilities positive such that
\begin{equation}\label{eq:middle}
 I_D-I_M\ge c G_0,\qquad
 I_M-I_W\ge c\sum_i(8p_i-3)^2v_i^2 .
\end{equation}
Off any fixed neighborhood of the contacts \eqref{eq:contact} with
$\|v\|_2=1$ the second gap has a positive lower bound. The normalized
likelihood vectors of $M$ include a finite set on which evaluation is
injective for polynomials of degree at most three on the probability
simplex.
\end{lemma}
\begin{proof}
Take a small box around the uniform vector in the first three affine
coordinates of the simplex. Take four distinct nodes per axis, the
product grid and all its permutations. This gives an experiment $J$:
each vector is a row of the channel matrix multiplied by a common
normalizing constant, using symmetry to make every column sum one.
Interpolation gives injectivity.

Start with the visible mixture $(W+D)/2$. In the $D$ part precede each
experiment by $W_{1-\tau}$, and add a branch of weight $\tau$ using
$J$, for $\tau>0$ small. Adjust the three total weights of full, empty
and uniformly chosen line revelation so that total mass, the Fisher
value at \eqref{eq:contact}, and its first derivative along
$p=(h,h,1/2-h,1/2-h)$ agree with their original values.
At $\tau=0$ the three Fisher values on this curve divided by the
input Fisher information in direction $(1,-1,0,0)$ are
$1,0,4h/3$. Thus the three conditions are independent. The necessary
adjustments are $O(\tau)$ and all weights stay positive. The trivial
empty map uses a one-symbol output. Other deterministic maps use
only their image alphabets. Every transition of the new experiment
is strictly positive.

For unit tangents the contact set is finite. Near each contact $G_0$
bounds below a constant times the squared distance to that set.
Indeed the first sum of \eqref{eq:classgap} controls the changes
of the two active probabilities and the two inactive tangent entries.
The tangent constraints $\sum_i v_i=0$, $\|v\|_2=1$ then control
the active entries. The two mixed partitions in the second sum
control the remaining probabilities. By symmetry and the three
conditions just imposed, the change of the Fisher form vanishes
to first order there. In detail, interchanging the active symbols
changes the contact tangent to its negative, and interchanging the
inactive symbols fixes it. Thus the only possible probability derivative
is along the displayed curve, and the tangent derivative on the unit
sphere vanishes. The change is $O(\tau)$ in $C^2$ on these fixed
neighborhoods. Both gaps there are consequently at least $cG_0$.

Away from these neighborhoods $G_0$ is bounded below by a positive
constant by compactness and lower semicontinuity, with the convention
for zero coordinates in \eqref{eq:classgap}. The same compactness
argument gives a uniform positive lower bound for $I_M-I_W$ for
small $\tau$: along any convergent subsequence with $\tau\to0$ the
lower limit is at least half the limiting $G_0$, by lower
semicontinuity of the quadratic-over-linear terms. For the other
gap, preceding a revelation by $W_{1-\tau}$ is a postprocessing of
the revelation itself, by adding independent uniform output noise.
The changes of weights and the $J$ branch cost at most $C\tau I_D$
since $D$ includes full revelation. Use $I_D=G_0+I_W\le G_0+C$
for unit tangents and take $\tau$ small. This proves the lemma.
\end{proof}

\subsection{Using a parity constraint without charging its degree}

Consider laws on $G^n$ satisfying a common family of affine binary
parity checks. Thus a check fixes a sum of nonzero binary linear
functions of the letters in its support. Let $w_i$ be the least size
of such a support containing $i$ and take $\rho_i$ as in
Theorem~\ref{thm:stab}. Put $d_i=\Delta-\rho_i$ and
$t_i=t_{\rm c}+\rho_i$.

Choose $u<1$ sufficiently close to one that the matrix $MW_u^{-1}$
is strictly positive. Its columns sum to one, so it has a nonzero
input-independent component. By data processing for the Fisher form,
$I_{W_u}-I_M\ge c I_{W_u}\ge c'\|v\|_2^2$. Here and below
mixtures of experiments keep a visible branch label. Put
\[
 M_i=(1-A_0\rho_i)M+A_0\rho_i W_u.
\]
Differentiating $\sum_j t^2v_j^2/((1-t)/4+tp_j)$ shows that
$c\|v\|_2^2\le\partial_t I_{W_t}\le C\|v\|_2^2$ near $t_{\rm c}$.
Take $A_0$ sufficiently large and then $\Delta_0$ sufficiently
small that $A_0\Delta_0\le1/2$. We have
\begin{equation}\label{eq:stronger}
 I_{M_i}-I_{W_{t_i}}\ge I_M-I_W\ge0 .
\end{equation}
We claim that for every prior on the common support and every
tangent on its support,
\begin{equation}\label{eq:covered}
 I_{W_{t_{\rm c}+\Delta}^{\otimes n}}\le I_{\bigotimes_i M_i} .
\end{equation}

Represent a tangent as the prior times a centered score $V$. Then
the output Fisher form is $\mathbb E\mathbb E[V|Y]^2$. When only
one experiment is varied, condition first on all observations other
than $Y_i$. For these fixed observations define
\[
 p_j=\Pr(X_i=j|Y_{-i}),\qquad
 v_j=\mathbb E[(V-\mathbb E[V|Y_{-i}])\ind_{\{X_i=j\}}|Y_{-i}] .
\]
The increment from observing $Y_i$ is exactly $I_{T_i}(p,v)$.
This proves the conditioning rule also for a score on the entire
input. Use at each coordinate the visible mixture
\[
 H_i=(1-\theta)W_{T_i}+\theta M_i,\qquad
 1/3\le\theta\le2/3,
\]
where each $T_i$ lies in a small fixed neighborhood of $t_{\rm c}$.
The key estimate, separately for each $i$ with $w_i<\infty$, is
\begin{equation}\label{eq:paritygap}
 \mathbb E(I_M-I_W)(p,v)\ge
             \exp(-Cw_i)\mathbb E\|v\|_2^2 .
\end{equation}

Fix a shortest parity check through $i$, of weight $w=w_i$, and denote its other
positions by $J$, $|J|\le w-1$. Condition on everything observed
outside that check. Normalize each likelihood vector $l_k$, $k\in J$,
to have sum one. Their entries have a fixed positive lower bound.
For $l=(l_k)_{k\in J}$ put
\[
 P_j(l)=\mathbb E[\ind_{\{X_i=j\}}\prod_{k\in J}l_k(X_k)],
 \qquad
 A_j(l)=\mathbb E[V\ind_{\{X_i=j\}}\prod_{k\in J}l_k(X_k)] .
\]
Set $Z=\sum_jP_j$, $A=\sum_j A_j$, $C_j=A_j Z-P_j A$ and
$B_j=8P_j-3Z$. Then $p_j=P_j/Z$, $v_j=C_j/Z^2$,
and $\exp(-Cw)\le Z\le1$ on all actual observations. The degrees
in each group of variables are at most two for $C_j$ and one for
$B_j$.

Maximize $\|v(l_0)\|_2$ on the fixed product grid from
Lemma~\ref{lem:middle}. Each grid tuple has probability at least
$\exp(-Cw)$ since the original $M$ branch has weight at least
$1/6$ on each site. The other branches may have very small weights.
Nevertheless
\[
 \sup_{\rm actual}\|v(l)\|_2\le\exp(Cw)\|v(l_0)\|_2
\]
by interpolating each $C_j$ one variable group at a time and using
the bounds on $Z$. Zero-weight branches are omitted. If $v(l_0)=0$
there is nothing to prove.
Off a small contact neighborhood, Lemma~\ref{lem:middle} at this
observation suffices. Otherwise all four $p_j(l_0)$ are bounded
below. This case is impossible for a weight-one check. For each
$j$, fixing all the other letters in the parity check determines a
nonzero binary linear function of $X_i$. Some assignment to the
other letters excludes $j$ and has conditional probability at least
$\exp(-Cw)$ before observing them: a symbol in the opposite class
has posterior mass bounded below at $l_0$, and there are at most
$4^{|J|}$ assignments. Indeed, for the opposite parity event $E$,
$\Pr(E)\ge Z(l_0)\Pr(E\mid l_0)$ because the likelihood product is
at most one, and $Z(l_0)\ge\exp(-Cw)$. At the corresponding tuple $l_*$ of simplex
vertices we have $P_j(l_*)=0$ and $|B_j(l_*)|\ge\exp(-Cw)$.

On the fixed grid of Lemma~\ref{lem:middle} let $\|\cdot\|_2$ here
denote the uniform root mean square. For one group the compact unit
spheres of polynomials of degrees at most two and one give
$\|fg\|_2\ge c\|f\|_2\|g\|_2$. Indeed a zero product on the grid
vanishes identically by interpolation, so one factor is zero.
For several groups apply this inequality one group at a time, replacing
the common variable in the two factors by independent variables
inside the sum of squares. Evaluation at any simplex point also costs
at most a constant per group by finite-dimensional norm equivalence.
Consequently
\[
 \|C_j B_j\|_2^2\ge
 \exp(-Cw)|C_j(l_0)|^2 |B_j(l_*)|^2 .
\]
Each grid tuple has conditional probability at least $\exp(-Cw)$.
Inserting this estimate into \eqref{eq:middle} and using the bounds
on $Z$ proves \eqref{eq:paritygap} after averaging. No check has to
pay for the estimates at its other positions.

Start at $W_{t_{\rm c}+\Delta}$ on each site. Replace the sites
successively by $\tfrac23W_{t_i+C_1d_i}+\tfrac13 M_i$. By the derivative
bounds, \eqref{eq:stronger} and the conditioning rule this can only
increase the Fisher form for $C_1$ sufficiently large. Fix $C_1$ first, then decrease
$\Delta_0$ so that the entire interpolation stays in the neighborhood
where the derivative bounds hold. Now let
$\theta$ run from $1/3$ to $2/3$ with
$T_i=t_i+C_1d_i(2-3\theta)$. The derivative of the full Fisher form
is the sum of the derivatives in the individual coordinates.
Each summand is bounded below by
\[
 \mathbb E(I_M-I_W)(p,v)-Cd_i\,\mathbb E\|v\|_2^2 .
\]
For $w_i<\infty$, choose the constants in
$d_i=\min\{\Delta,c\exp(-Cw_i)\}$ using \eqref{eq:paritygap}.
For $w_i=\infty$ we have $d_i=0$. All the summands are nonnegative.
Replace the final mixtures by $M_i$ coordinate by coordinate using
\eqref{eq:stronger}. This proves \eqref{eq:covered}.

\subsection{Conclusion of the stabilizer bound}

For either pair of laws used in the terminal calculation all words
lie in $S^\perp$ and satisfy every stabilizer parity check. Apply
\eqref{eq:covered} on the open segment between the two laws.
Integration in \eqref{eq:integrate} gives
$R_{W_t^{\otimes n}}\ge R_{\bigotimes_i M_i}$.

Both $M$ and $W_u$ have positive entries, so their power moments
differ from one by at most $Cs\|P-Q\|_2^2$ for single-letter
laws. Power moments are affine in visible mixing probabilities.
Hence $|R_{M_i}-R_M|\le Cs\rho_i\|P-Q\|_2^2$. Using the quartic
margin of Lemma~\ref{lem:harmonic} and completing the square gives
\[
 R_{M_i}\ge\mathbb E_F R_{D_F}-Cs\rho_i^2
          \ge \exp(-C's\rho_i^2)\mathbb E_F R_{D_F}.
\]
In the last step the expectation is at least $3/8$ by the empty
revelation. The multiplicative factor passes through the conditioning
argument of Lemma~\ref{lem:harmonic} by homogeneity. Tensorizing gives
the same comparison with factor $\exp(-Cs\sum_i\rho_i^2)$ and
independent patterns. Applying the two terminal calculations yields
\eqref{eq:stabpart} and \eqref{eq:stabherald}. This completes the
proof of Theorem~\ref{thm:stab}.
\hfill$\square$

\section{What remains at the threshold}\label{sec:discussion}

Two sufficient conditions at the cloning point would establish
$q_*=1/4$. The first is a sequence of codes with $d\to\infty$ and
$F_e=d^{-o(1)}$. This would give $\xi(N_{t_{\rm c}})=0$ and hence
$\xi(N_t)=0$ for every $t>t_{\rm c}$ by output degradation.
Theorems~\ref{thm:dimension} and~\ref{thm:assisted} would then yield
positive capacity throughout the open interval $q<1/4$. The second
condition is a sequence of exact logical subsystems \eqref{eq:logical}
at $t_{\rm c}$ with $h=o(\log d)$, by Theorem~\ref{thm:bridge}.
The first would require
$\log d=o(n)$ by Theorem~\ref{thm:logclone}, and any sequence with
$F_e$ bounded below would need $n$ at least a positive power of $d$.
Theorem~\ref{thm:stab} excludes every full stabilizer code from the
first construction. For the second, \eqref{eq:swap} forces the logical
dimension to diverge and Theorem~\ref{thm:correlation} forces a large
loss of intersite correlations. Neither construction follows from a
positive symmetric-side rate.

In the other direction it suffices to prove \eqref{eq:opening-price}
at a single $t>t_{\rm c}$. The quantitative obstruction is visible
already at the cloning point. If $0<h\ll n$, optimizing
\eqref{eq:allstate} there gives
\[
 S(B^n)-S(E^n)\le C h\log(\mathrm e n/h).
\]
The one-site lower examples in Theorem~\ref{thm:sharp} require a
logarithm when the memory is arbitrary. A proof that removes it on
the full block must exploit restrictions beyond those imposed in the
one-site problem. A second difficulty for $t>t_{\rm c}$ is the
positive residual at $h=0$ when the memory is unrestricted. The
two-path argument eliminates that residual up to an exponential
length. An extension of \eqref{eq:less} to every blocklength at
one fixed $t>t_{\rm c}$ would prove $q_*<1/4$. The actual threshold remains unknown.

If the threshold is interior, Theorem~\ref{thm:response} gives a
separate question about the length needed to observe it. An input
that crosses zero with $n\epsilon\to0$ must have
$J/(nF)\to\infty$. In particular, for any fixed $L$ its total
receiver weight $\sum_{i,P}T_L(P)$ must grow relative to $nF$.
The issue is whether local Pauli operators can transfer enough
weight between widely separated eigenvalues at the receiver while
the joint state has such a small entropy gap.

\paragraph{AI use.}
This manuscript was developed with substantial AI assistance
in mathematical exploration, proof checking and writing. Its claims
are research results proposed for independent human review. No
external review or priority determination is implied.

\phantomsection

\end{document}